\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.85cm,bottom=2.85cm,left=3.05cm,right=3.05cm,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{infwarerr.sty}{}{\expandafter\def\csname ver@epstopdf-base.sty\endcsname{}}
\usepackage{amsmath,amsthm,array,tabularx,longtable,graphicx,url}
\usepackage{stix2}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{7pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 1pt}%
}
\makeatletter
\let\orig@itemize\itemize
\def\itemize{\orig@itemize\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}
\let\orig@enumerate\enumerate
\def\enumerate{\orig@enumerate\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}

\def\section{\@startsection{section}{1}%
  \z@{2.2\linespacing\@plus\linespacing}{1.0\linespacing}%
  {\normalfont\large\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{1.5\linespacing\@plus.5\linespacing}{0.55\linespacing}%
  {\normalfont\normalsize\bfseries}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{1.1\linespacing\@plus.4\linespacing}{0.35\linespacing}%
  {\normalfont\normalsize\itshape}}

\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep10\p@\@plus3\p@\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\addvspace{6pt plus 2pt}%
}

\def\@settitle{\begin{center}\baselineskip17pt\Large\bfseries
  \@title\end{center}}
\def\@setauthors{\begin{center}\vspace{12pt}\normalsize\scshape
  Lucas Duchet-Annez\end{center}}
\makeatother

\newcommand{\toprule}{\noalign{\hrule height 0.9pt}\noalign{\vskip 4pt}}
\newcommand{\midrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.45pt}\noalign{\vskip 4pt}}
\newcommand{\bottomrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.9pt}}

\newcommand{\secguide}[1]{%
  \par\medskip\noindent{\small\emph{#1}}\par\bigskip\noindent\ignorespaces}

\newtheoremstyle{plainopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\itshape}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}
\newtheoremstyle{defopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\normalfont}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}
\newtheoremstyle{remopen}
  {10pt plus 2pt minus 2pt}
  {10pt plus 2pt minus 2pt}
  {\normalfont}
  {}
  {\itshape}
  {.}
  {0.6em}
  {}

\theoremstyle{plainopen}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{defopen}

\newtheorem{counterexample}[theorem]{Counterexample}
\theoremstyle{remopen}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbf{Z}}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\A}{\mathbf{A}}
\newcommand{\G}{\mathbf{G}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\N}{\mathbf{N}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\sL}{\mathscr{L}}
\newcommand{\sS}{\mathscr{S}}
\newcommand{\sY}{\mathscr{Y}}
\newcommand{\fC}{\mathfrak{C}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\Zhat}{\widehat{\mathbf{Z}}}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spf}{Spf}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Fin}{Fin}
\DeclareMathOperator{\FLC}{FLC}
\DeclareMathOperator{\FEt}{FEt}
\DeclareMathOperator{\Vect}{Vect}
\DeclareMathOperator{\Fitt}{Fitt}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\WCart}{WCart}

\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\sh}{\mathrm{sh}}
\newcommand{\perf}{\mathrm{perf}}
\newcommand{\parco}{\mathrm{par}}
\newcommand{\conj}{\mathrm{conj}}
\newcommand{\HT}{\mathrm{HT}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\pt}{\mathrm{pt}}

\begin{document}

\title[Obstruction Map for Two-Leg Shtukas over $\Spec\Z{[1/23]}$]{An Obstruction Map for Rank-Two, Two-Leg Shtukas\\
over $\Spec\Z[1/23]$:\\
Adelic Closings, Tate Ceilings, Witt Parameters,\\
and the Two-Leg Dilemma}

\author{Lucas Duchet-Annez}
\thanks{ORCID: \texttt{0009-0000-3038-308X}}
\date{December 2026}

\begin{abstract}
We assemble an obstruction map for the open problem of constructing rank-two, two-leg ``absolute shtukas'' over $S = \Spec\Z[1/23]$ (Wall~B). This paper does not solve that problem; it maps why concrete rank-two candidate constructions across adelic Hecke stacks, bounded Witt flag resolutions, elliptic moduli, Nygaard-filtered prismatizations, punctured two-mark lattices, connected two-prime Witt parameters, horizontal Witt graphs, relative curves over collision models, framed slices, and punctured-neighbourhood links all fail to produce a non-imported, non-abelian two-leg arithmetic realization, and isolates the exact remaining gluing datum.

Working over the collision topos $B = \cG^{\Z}$ with domain axiom~\textup{(V$'$)} under the standing equivalence $\FLC(\cG^{\Z}) \simeq \Fin(\Pi^2)$ ($\Pi = \pi_1^{\et}(S)$, proved in an unpublished companion manuscript on the two-leg base together with the finite-cover extension of \texttt{2612.06244v3}), retaining a constant rational adelic lattice $\sL = [\GL_2(\Q)\backslash\GL_2(\A_f)/K]$ repairs individual prime-deletion arrows on open flags, but fails descent to a single all-prime stack by a two-unipotent neighbourhood obstruction on $S_{\et}$, and admits no source-preserving fusion isomorphism at a repeated prime because $K(p)$ acts trivially on independent flags while $K(p) \not\subset \Gamma_0(p^2)$, the stabilizer of the cyclic chain, so $K(p)$ moves cyclic chains. For a closing stack decomposing into constant-group quotients whose arithmetic transports fix the index set and groups and whose equivariant fibre complexes are Tate-split, ordinary cohomology carries only trivial or Tate arithmetic action; rationality of the source alone does not suffice (cubic $t^3 - t - 1$ counterexample). Constant lattices with bounded Witt flags stay beneath a Tate ceiling; two-leg contractions on residue flags and generic mark grids are genuinely coupled yet yield sums of products of one-leg Tate characters ($1 + p^{a-b}$ and $1 + \tau(g)\tau(h)^{-1}$, giving $5/3$ at $(F_2, F_3)$), while the local Drinfeld-curve plane satisfies $F^2 = -p$, which a Chebotarev splitting-prime test excludes from any nonzero global continuous $23$-adic representation of $\Pi$. We establish pointwise B\'ezout with its exact hypotheses alongside an index-two slice counterexample and a globally nonsplit extension invisible on every ordinary stalk. On $(\WCart_p^{\mathcal N})^2$, elementary Nygaard closings form a stack with non-rational points yet pure Tate cohomology and no mixed $(2,3)$ structural chart; on the punctured generic collided tower, the nonconstant two-mark \v{C}ech class $[c/(ab)]$ vanishes identically on separation and the localized ring has only the identity natural endomorphism. A connected two-prime Witt parameter $A_0 = W_M(\Z_{(2,3)})$ exists, but no point model of $\cG^{\Z}$ maps into it, effective Cartier modifications vanish at every characteristic-zero ghost by absolute flatness, and lifting to horizontal graphs on $\PP^1_{W_M(R)}$ with legs read as structural maps through a single $\PP^1$-projection forces both leg pullbacks to coincide on finite covers with diagonal arithmetic image $\Delta\Pi$ while failing the bilateral tail axiom for all-horizontal translates by a non-Noetherian horizontal tail lemma.

Finally, placing a relative curve $\PP^1_A$ directly on $\cG^{\Z}$ and reading the legs via zero-section intersections keeps the regular torsors independent, yet componentwise relative curves split on separated models and the creation class $h_2 - h_1$ is not globally invariant; smooth Fermat-type families show that non-Tate cohomology survives through collision, while finite covers of principal framed opens $V_f$ carry non-abelian monodromy ($C_{23}\wr C_{23}$) that does not descend to $B$ (and $f = 1$ returns $\Fin(\Pi^2)$); smooth-proper axis evaluations recover only $S(g,h) = \tr(\rho_0(g)\rho_0(h)^{-1})$; and the separated open is a product of topoi $E_1 \times E_2$ whose punctured-neighbourhood direct image factors canonically as $Rj_*(A_1 \boxtimes^{\mathbf L} A_2) \simeq K_1(A_1) \otimes^{\mathbf L} K_2(A_2)$. Together, these results refine the two-leg dilemma: bases tested here whose legs are two structural sections of a single $\PP^1$-projection or subterminal target collapse the legs to $\Delta\Pi$ (violating the necessary regular-torsor transitivity screen on the relevant separated component), whereas on $\cG^{\Z}$---which already passes that screen---every canonical construction computed so far is one-slot, leaving an intrinsic non-one-slot gluing morphism at collision as the remaining datum, directly parallel to the residual geometric K\"unneth problem of \texttt{2612.12535v1}.
\end{abstract}

\maketitle

\clearpage
\setcounter{tocdepth}{2}
{\small\linespread{1.05}\selectfont\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction: Wall~B, Scope, Prior Overlap, and Verification}
\label{sec:intro}

\secguide{This section sets the notation for the Wall~B requirements S1--S9, summarizes the standing preliminaries on the collision base $\cG^{\Z}$, illustrates one hypothetical anatomy of a candidate base distinguishing the one proved necessary negative screen from unproved design targets, records the exact boundary with earlier preprints in this series, and states the verification status.}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,296)(0,0)
  \put(0,0){\includegraphics{figures/fig1_candidate_anatomy.pdf}}
  \put(190,287){\makebox(0,0){\scriptsize\bfseries Necessary Screen: Transitive Canopy $g_1^*(T_1)\times g_2^*(T_2)$}}
  \put(190,275){\makebox(0,0){\tiny 1 orbit on separated $U$ (Thm.~\ref{thm:common-target}); already met by $\cG^{\Z}$ \& \S\ref{subsec:rel-curve}}}
  \put(28,188){\makebox(0,0){\scriptsize $B_1$}}
  \put(28,178){\makebox(0,0){\tiny $\pi_1(B_1)\simeq\Pi$}}
  \put(66,221){\makebox(0,0){\scriptsize $g_1$}}
  \put(390,186){\makebox(0,0){\scriptsize $B_2$}}
  \put(390,176){\makebox(0,0){\tiny $\pi_1(B_2)\simeq\Pi$}}
  \put(348,216){\makebox(0,0){\scriptsize $g_2$}}
  \put(378,287){\makebox(0,0){\tiny\itshape fails screen: $\Delta\Pi$}}
  \put(378,244){\makebox(0,0){\tiny $|H|$ slices (Thm.~\ref{thm:horiz-diagonal})}}
  \put(66,142){\makebox(0,0){\scriptsize $C_{(2,3)}$}}
  \put(66,131){\makebox(0,0){\tiny\itshape target: Cartier}}
  \put(66,122){\makebox(0,0){\tiny $D_1(2), D_2(3)$}}
  \put(141,160){\makebox(0,0){\tiny $E \dashrightarrow E'$}}
  \put(236,184){\makebox(0,0){\tiny\itshape hypothetical: intrinsic collision gluing}}
  \put(236,174){\makebox(0,0){\tiny (non-one-slot, escaping Thm.~\ref{thm:derived-factorization} \& $5/3$)}}
  \put(232,131){\makebox(0,0){\tiny $D_1\!=\!D_2$}}
  \put(355,150){\makebox(0,0){\scriptsize $C_{(\eta,3)}$}}
  \put(362,139){\makebox(0,0){\tiny\itshape target: Cartier}}
  \put(362,130){\makebox(0,0){\tiny at char-$0$}}
  \put(58,31){\makebox(0,0){\scriptsize\itshape Leg 1 ($2,3,5,\dots,\eta$)}}
  \put(288,20){\makebox(0,0){\scriptsize\itshape Leg 2 ($2,3,5,\dots,\eta$)}}
  \put(126,18){\makebox(0,0){\tiny $(2,3)\in U$}}
  \put(248,47){\makebox(0,0){\tiny prime deletion}}
  \put(333,73){\makebox(0,0){\tiny $(\eta,3)$}}
  \put(244,113){\makebox(0,0){\tiny\bfseries closed collision $Z$}}
  \put(64,85){\makebox(0,0){\tiny $23$ excised}}
  \put(378,29){\makebox(0,0){\tiny\itshape obstructed: flat $W_M(k)$}}
  \put(378,20){\makebox(0,0){\tiny char-$0$ dust (Thm.~\ref{thm:witt-flatness-cohom})}}
\end{picture}
\caption{Hypothetical schematic anatomy of a candidate for Wall~B over $\Spec\Z[1/23]$ (not constructed; open problem). Only the top canopy condition---transitivity of the pulled-back regular torsor product $g_1^*(T_1)\times g_2^*(T_2)$ on the separated component $U$ rather than $|H|$ diagonal $\Delta\Pi$ slices (Theorem~\ref{thm:common-target})---is a \emph{proved necessary negative screen}, and it is already met by $\cG^{\Z}$ and by the relative curve $\PP^1_A$ of Section~\ref{subsec:rel-curve}. The middle and bottom tiers depict \emph{hypothetical design targets} suggested by the obstructions: relative curve fibres keeping Cartier divisors at characteristic zero (unlike absolutely flat $W_M(k)$ dust, Theorem~\ref{thm:witt-flatness-cohom}) together with an \emph{intrinsic non-one-slot gluing at collision} that escapes derived factorization $Rj_*(A_1\boxtimes^{\mathbf L} A_2)\simeq K_1(A_1)\otimes^{\mathbf L} K_2(A_2)$ (Theorem~\ref{thm:derived-factorization}) and the Tate/vanishing ceilings of Sections~\ref{sec:tate-excursions}--\ref{sec:nygaard-punctured}.}
\label{fig:candidate-anatomy}
\end{figure}

\subsection{Setup and the open problem (Wall~B)}
\label{subsec:setup}

Throughout, let $S = \Spec\Z[1/23]$, fix a geometric generic point $\bar\eta = \Spec\overline{\Q}$ of $S$, and set $\Pi = \pi_1^{\et}(S, \bar\eta)$. Write $\Fin(G)$ for the category of finite sets with continuous action of a profinite group $G$, $\FLC(\cE)$ for the category of finite locally constant objects of a topos $\cE$, and $\FEt(X)$ for the category of finite \'etale covers of a scheme or ring $X$. Unless stated otherwise, coefficients are $\Lambda = \Z_{23}$ or $L = \Q_{23}$ (always constructed from finite quotients $\Z/23^j\Z$ before passing to limits), and $F_r$ denotes geometric Frobenius on cohomology (with explicit notice whenever arithmetic Frobenius on covariant Tate modules is used).

In the function-field Langlands program~\cite{Laf18} and in the local $p$-adic setting~\cite{FS21}, two-leg shtukas are parametrized by a base carrying two moving Cartier legs whose partial Frobenius descent recovers the product of two independent fundamental groups, with the relations inside each factor produced internally by the geometry of the curve rather than imported externally. Over $S = \Spec\Z[1/23]$, the corresponding mixed-characteristic problem---referred to in this series as \emph{Wall~B}---asks for a base and rank-two modification moduli meeting nine structural requirements (S1--S9):
\begin{itemize}
\item[\textbf{S1}] \emph{Mixed primes:} a single test object carries legs at two distinct primes $p \neq \ell$ simultaneously.
\item[\textbf{S2}] \emph{Moving legs:} both leg positions move in positive-dimensional families rather than discrete torsion or fixed-degree isogenies.
\item[\textbf{S3}] \emph{Intrinsic prime:} a leg's position determines its active prime rather than carrying an external label.
\item[\textbf{S4}] \emph{Closed collision:} the collision locus where the two legs meet is closed.
\item[\textbf{S5}] \emph{Presentation independence:} collision is independent of the choice of coordinate presentation.
\item[\textbf{S6}] \emph{Cartier modifications:} legs support elementary modifications as effective Cartier divisors on a relative curve.
\item[\textbf{S7}] \emph{Non-abelian monodromy:} each leg retains non-abelian finite monodromy.
\item[\textbf{S8}] \emph{Non-imported relations (morphism form):} relations between primes are produced internally by leg morphisms $g_i \colon \mathcal X \to B_i$ to incarnations of $S$ with $\pi_1(B_i) \simeq \Pi$, rather than imported as an abstract group or pre-supplied modular Galois representation. Over $\Spec\Z$, taking $B_1 = B_2 = S$ in any fibred category over schemes forces $g_1 = g_2$ because $S \hookrightarrow \Spec\Z$ is a monomorphism (\emph{terminality wall}; see~\cite[Remark~5.2]{Duc26-12535}).
\item[\textbf{S9}] \emph{Partial Frobenius:} for each prime $\ell \neq 23$, an operation fixing leg~$1$ and acting on the leg-$1$ fibre as $\Frob_\ell$, with Galois on the fibre central in what these generate (and symmetrically with legs exchanged).
\end{itemize}
The core geometric tension isolated in Wall~B is the simultaneous requirement \textbf{S2+S3 over adelic $\mathrm{Bun}_G$}: to find a continuous, connected parameter space for leg positions over $\Spec\Z$, compatible with adelic Hecke modifications at fixed primes, in which a leg's position determines its prime and legs at different primes can meet.

\paragraph{\emph{Plain statement of scope.}}
\textbf{This paper does not solve Wall~B.} It constructs neither two-leg absolute shtukas over $\Z$ nor an unrestricted rank-two arithmetic realization. Instead, it proves a systematic map of obstructions explaining precisely why twelve concrete lines of rank-two constructions---across frozen and unfrozen adelic Hecke stacks, bounded Witt flags, elliptic moduli, residue and generic excursions, Nygaard closings, punctured two-mark lattices, connected two-prime Witt parameters, horizontal Witt graphs on $\PP^1_{W_M(R)}$, relative curves over collision models, principal framed opens, and punctured-neighbourhood links---all fail to cross Wall~B, and isolates the exact remaining gluing datum. Every statement is scoped narrowly to the specific construction tested; where a stronger candidate dichotomy fails, we include the exact counterexample alongside the corrected theorem.

\subsection{Preliminaries on the collision base $\cG^{\Z}$}
\label{subsec:preliminaries}

Several sections take as input the two-leg collision topos $B = \cG^{\Z}$ equipped with its domain axiom~\textup{(V$'$)}; we collect here the notation, tower presentation, and exact attribution of imported results.

In~\cite{Duc26-06244}, the two-leg tower theory $\mathbb T_{\mathrm{BD}}^{\Z}$ classifies a $\Z[1/23]$-algebra $\cA$ equipped, for each leg $i \in \{1,2\}$ and integer $n \in \Z$, with regular principal mark and tail ideals $I_{i,n}$ and $K_{i,n}$ (given by unary generator predicates $\mu_{i,n}, \tau_{i,n}$) satisfying the bilateral tail recursion $K_{i,n+1} = I_{i,n} K_{i,n}$, henselian-pair axioms, and the domain axiom~\textup{(V$'$)} asserting that each single-mark quotient $D_{i,n} = \cA / I_{i,n}$ is a domain (we write $I_i = I_{i,0}$ and $D_i = \cA / I_i$ at index~$0$). Every point model $A$ of $\cG^{\Z}$ is either a \emph{collided} strictly henselian local ring (where both $I_{1,n}, I_{2,m}$ lie in the unique maximal ideal $\fm_A$) or a \emph{separated} product $A = N_1 \times N_2$ of two strictly henselian local rings (where $I_{1,n}$ is proper in $N_1$ and unit in $N_2$, and symmetrically for $I_{2,m}$)~\cite[\S 2]{Duc26-06244}. The separated locus forms an open subtopos $j \colon U \hookrightarrow B$ with closed collided complement $i \colon Z \hookrightarrow B$.

Explicit universal test rings are built from the tower polynomial ring~\cite[Example~2.14]{Duc26-06244}
\[
  R_{\Z} = \Z[1/23]\bigl[\iota_{i,n}, \kappa_{i,n} \ (i \in \{1,2\},\, n \in \Z)\bigr]
  \big/ (\kappa_{i,n+1} - \iota_{i,n} \kappa_{i,n})
  = R^{(1)} \otimes_{\Z[1/23]} R^{(2)},
\]
where $R^{(i)}$ involves only leg-$i$ variables. Let $Q \subset R_{\Z}$ be the all-mark-and-tail origin ideal generated by all $\iota_{i,n}, \kappa_{i,n}$, and let $J'_i \subset R_{\Z}$ be the prime ideal generated by all $\iota_{i,n}, \kappa_{i,n}$ of leg~$i$ (in the one-leg ring $R^{(i)}$, we write $J_0$ for the corresponding zero-section ideal of all marks and tails). The rings $R_{\Z}$, $R^{(i)}$, and $R_{\Z}/(\iota_{i,n})$ are filtered colimits of regular polynomial stages over $\Z[1/23]$, hence normal domains; consequently, the strict henselization $C = (R_{\Z})_Q^{\sh}$ is a collided model satisfying~\textup{(V$'$)}, and $N_1 \times N_2 = (R_{\Z})_{J'_1}^{\sh} \times (R_{\Z})_{J'_2}^{\sh}$ is a separated model receiving the canonical \emph{transverse separation arrow} $C \to N_1 \times N_2$ (sending the active variables of each leg to the maximal ideal of its factor and the opposite variables to units). More generally, for any collided (resp.\ separated) model $A$, strict localization of $R_{\Z}$ with auxiliary polynomial variables gives universal collided (resp.\ separated) test rings mapping to $A$ whose finite-stage strict localizations are regular local rings with $\iota_{1,0}, \iota_{2,0}$ remaining independent regular parameters~\cite[\S 2]{Duc26-06244}, \cite[\S 3]{Duc26-twoleg}.

\paragraph{\emph{Standing attribution of the two-leg equivalence and arithmetic slices.}}
The published preprint~\cite{Duc26-06244} proves the point-ring classification above and \emph{finite-cover extension} (full faithfulness of restriction $\FLC(\cG^{\Z}) \hookrightarrow \FLC(U)$ under~\textup{(V$'$)}), while explicitly disclaiming essential surjectivity onto $\Fin(\Pi^2)$. The full identification
\begin{equation}
\label{eq:standing-flc}
  \FLC(\cG^{\Z}) \;\xrightarrow{\;\sim\;}\; \FLC(U) \;\xleftarrow{\;\sim\;}\; \Fin(\Pi^2)
  \qquad \text{(under \textup{(V$'$)}}),
\end{equation}
together with the two ring-valued leg morphisms $B \to B\Pi$ (sending a finite \'etale $S$-algebra $R_H$ to $\Hom_{\Z[1/23]}(R_H, D_i)$), the separated arithmetic piece $t \colon S_{\et} \times S_{\et} \to U$ (and its one-leg slice $S_{\et} \to B$ obtained by fixing the second factor at $\bar\eta$), and the collided arithmetic piece $\delta \colon S_{\et} \to Z$, is proved in the unpublished companion manuscript~\cite{Duc26-twoleg} (self-checked, not externally refereed). Throughout this paper, whenever a result invokes~\eqref{eq:standing-flc} or the pieces $t, \delta$ (notably Theorem~\ref{thm:no-all-prime-stack}, Theorem~\ref{thm:pointwise-bezout}(3), the $\cG^{\Z}$ example of Theorem~\ref{thm:common-target}(2), and Section~\ref{sec:curves-links}), those inputs are taken as an explicit standing hypothesis imported from~\cite{Duc26-twoleg}.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,224)(0,0)
  \put(0,0){\includegraphics{figures/fig1_obstruction_landscape.pdf}}
  \put(69,207){\makebox(0,0){\scriptsize\bfseries Adelic \& Flags (\S\S\ref{sec:adelic}--\ref{sec:tate-excursions})}}
  \put(69,187){\makebox(0,0){\tiny Frozen/unfrozen $\sS_{p,q}, \cU_\Sigma$}}
  \put(69,175){\makebox(0,0){\tiny $(u,v)$ fails all-prime stack}}
  \put(69,163){\makebox(0,0){\tiny $K(p) \not\subset \Gamma_0(p^2)$ fusion}}
  \put(69,140){\makebox(0,0){\tiny Tate-split quotients $\Rightarrow$ Tate}}
  \put(69,128){\makebox(0,0){\tiny Bounded Witt flags: Tate ceiling}}
  \put(69,116){\makebox(0,0){\tiny Excursions: $1+p^{a-b}$, $5/3$}}
  \put(69,94){\makebox(0,0){\tiny Drinfeld cover $Y_p$: $F^2=-p$}}
  \put(69,82){\makebox(0,0){\tiny Chebotarev $\Rightarrow I\equiv -I\ (23)$}}
  \put(69,70){\makebox(0,0){\tiny Elliptic $eW$: product control}}
  \put(210,207){\makebox(0,0){\scriptsize\bfseries B\'ezout \& Nygaard (\S\S\ref{sec:bezout}--\ref{sec:nygaard-punctured})}}
  \put(210,187){\makebox(0,0){\tiny Pointwise B\'ezout (H1--H3)}}
  \put(210,175){\makebox(0,0){\tiny Index-2 slice counterexample}}
  \put(210,163){\makebox(0,0){\tiny Nonsplit $\rho$, $\alpha_1\smile\alpha_2$ on $U$}}
  \put(210,140){\makebox(0,0){\tiny Shared Nygaard $\fC_p=[Z/T]$}}
  \put(210,128){\makebox(0,0){\tiny Retracts to $\G_m^4\times BT$ (Tate)}}
  \put(210,116){\makebox(0,0){\tiny Mixed $(2,3)$ chart: $1=0$}}
  \put(210,94){\makebox(0,0){\tiny Punctured $U_{\mathrm{punc}}=D(a)\cup D(b)$}}
  \put(210,82){\makebox(0,0){\tiny $[c/(ab)]\mapsto 0$ on separation}}
  \put(210,70){\makebox(0,0){\tiny $\End(\cA[1/(I_1I_2)])=\{\id\}$}}
  \put(351,207){\makebox(0,0){\scriptsize\bfseries Witt, Curves \& Links (\S\S\ref{sec:witt-param}--\ref{sec:curves-links})}}
  \put(351,187){\makebox(0,0){\tiny $A_0=W_M(\Z_{(2,3)})$: flat char-$0$}}
  \put(351,175){\makebox(0,0){\tiny $\PP^1_{W_M(R)}$: $e_+^*\simeq e_-^*\implies\Delta\Pi$}}
  \put(351,163){\makebox(0,0){\tiny Horizontal tail lemma fails (T)}}
  \put(351,140){\makebox(0,0){\tiny $\PP^1_A$ on $\cG^{\Z}$: independent legs}}
  \put(351,128){\makebox(0,0){\tiny Componentwise curves split on $U$}}
  \put(351,116){\makebox(0,0){\tiny Fermat non-Tate; $V_f$ no descent}}
  \put(351,94){\makebox(0,0){\tiny Smooth-proper: $\tr(\rho_0(g)\rho_0(h)^{-1})$}}
  \put(351,82){\makebox(0,0){\tiny $U\simeq E_1\times E_2$: $Rj_*$ factors}}
  \put(351,70){\makebox(0,0){\tiny Link: Kummer $\bigwedge$ vs.\ $0$ at $C_=$}}
  \put(210,36){\makebox(0,0){\scriptsize\bfseries Proved Necessary Screen vs.\ Remaining Datum (\S\ref{sec:dilemma})}}
  \put(210,23){\makebox(0,0){\tiny\emph{Proved necessary screen:} transitive $g_1^*(T_1)\times g_2^*(T_2)$ on $U$ (already met by $\cG^{\Z}$ \& \S\ref{subsec:rel-curve})}}
  \put(210,12){\makebox(0,0){\tiny\emph{Remaining datum on $\cG^{\Z}$:} intrinsic non-one-slot gluing at collision (cf.\ K\"unneth problem of \texttt{2612.12535v1})}}
\end{picture}
\caption{Overview of the obstruction map established in Sections~\ref{sec:adelic}--\ref{sec:curves-links}. The bottom panel separates the one proved necessary negative screen (Theorem~\ref{thm:common-target}(3), already satisfied by $\cG^{\Z}$ and its relative curve $\PP^1_A$) from the remaining gluing datum isolated in Section~\ref{sec:dilemma}.}
\label{fig:obstruction-landscape}
\end{figure}

\subsection{Relationship to earlier papers in the series}
\label{subsec:overlap}

This paper continues a sequence of Hexagon preprints on absolute shtuka obstructions, collision topoi, and relative rank-two constructions~\cite{Duc26-05608,Duc26-05616,Duc26-05618,Duc26-06087,Duc26-06113,Duc26-06114,Duc26-06244,Duc26-06245,Duc26-10479,Duc26-11144,Duc26-11255,Duc26-12126,Duc26-12535} (together with the unpublished two-leg base manuscript~\cite{Duc26-twoleg}). To avoid repetition and make clear what is new here, we record the exact boundary with each prior publication:
\begin{itemize}
\item \emph{Collision geometry, ordered modifications, and ringed-topos substitutes}~\cite{Duc26-05608,Duc26-05616,Duc26-05618,Duc26-10479} build finite-cover substitutes $\cR_J, \mathbf Y_I, \mathbf U_I, \mathbf V_I$, ordered Hecke modifications and interchange blow-ups, and intrinsic characterizations of arithmetic gluing; \cite{Duc26-06113,Duc26-06114} study nonabelian chief factors in two-leg reciprocity and matched bundles on the marked Witt site; \cite{Duc26-06244} proves finite-cover extension under~\textup{(V$'$)}, point-ring classification, and the tail-free Belair--Elkies obstruction on $\cG^{\Z}$; \cite{Duc26-06245} treats finite \'etale covers and partial Frobenius spans on glued Nygaard-filtered prismatizations; and~\cite{Duc26-twoleg} (unpublished) proves~\eqref{eq:standing-flc} and constructs the arithmetic pieces $t, \delta$. Here we take $\cG^{\Z}$ and $\WCart_p^{\mathcal N}$ as input bases and prove new stack-theoretic, cohomological, relative-curve, and derived-link obstructions \emph{above} them: the $(u,v)$ neighbourhood obstruction to an all-prime adelic stack, the $K(p) \not\subset \Gamma_0(p^2)$ fusion obstruction, the Tate ceiling for bounded Witt flags and Nygaard closings $\fC_p = [Z/T]$, the vanishing of $[c/(ab)]$ on separation, the componentwise curve splitting and frame-slice finite-cover classification $V_f$, and the derived factorization $Rj_*(A_1\boxtimes^{\mathbf L} A_2) \simeq K_1(A_1)\otimes^{\mathbf L} K_2(A_2)$.
\item \emph{Single-prime gluing no-go and Drinfeld-lemma obstructions}~\cite{Duc26-06087,Duc26-12535}: \cite{Duc26-06087} rules out gluing local single-prime blocks $(H_p \times H_q)$ to three global vertices $(1,2,\Delta)$ up to isomorphism. \cite{Duc26-12535} proves one-leg single-orbit recognition $\Fin(\Pi) \simeq \FLC(Y_1)$ and pure finite-cover obstructions over a common base, including the common-torsor diagonal obstruction, the $S_3$ orbit count ($6$ diagonal orbits vs.\ $1$ transitive $36$-sheet orbit), the connectedness/transitivity/surjectivity equivalence, the terminality wall for structural maps to $S$, and two-ghost Witt patching (which already detects scalar leg coincidence on a finite Witt window). We explicitly credit~\cite{Duc26-12535} for the core common-target/transitivity mechanism in Theorems~\ref{thm:horiz-diagonal} and~\ref{thm:common-target}. What is new here is: the adelic Hecke return rationality theorem, the Chebotarev splitting-prime obstruction to $F_p^2 = -p$, the generic mark-grid excursion $1 + \tau(g)\tau(h)^{-1} = 5/3$, the pointwise B\'ezout counterexamples (index-two slice and nonsplit stalk-invisible extension), the connected two-prime Witt parameter $W_M(\Z_{(2,3)})$ and its absolute flatness, the application of common-target diagonal collapse to horizontal graphs on $\PP^1_{W_M(R)}$, the infinite grid description of $\FEt(W_M(R))$, the ``connectedness is not the obstruction'' counterexamples (Theorem~\ref{thm:common-target}(2)), the non-Noetherian horizontal tail lemma, and the relative-curve, frame-slice, and derived-link results of Section~\ref{sec:curves-links}.
\item \emph{Rank-two ordered-plane, fourth-order, and simultaneous-lift papers}~\cite{Duc26-11144,Duc26-11255,Duc26-12126} construct relative one-leg and simultaneous-lift rank-two realizations (primitive witness descent, fourth-order modifications to the signed Legendre curve, and bounded geometric inputs on simultaneous lifts, with pseudo-torsor and bare-fibre obstructions). Those papers work with simultaneous lifts or fixed-slot Legendre transport rather than two independent prime-varying adelic/Witt/Nygaard/curve legs over $\cG^{\Z}$ or $\PP^1_{W_M(R)}$.
\end{itemize}

\subsection{Verification status}
\label{subsec:verification}

Proofs of the main theorems and lemmas in Sections~\ref{sec:adelic}--\ref{sec:curves-links} are given in full or sketched with exact references to the standing base~\cite{Duc26-06244,Duc26-twoleg} and published literature. Twelve standalone Python verification scripts (located in the project's \texttt{reports/} directory and executed under \texttt{python3 -I}) independently check the finite numerical identities, cohomology tables, modular trace values, Farey orbit decompositions, Witt ghost congruences, finite-field framed closing counts, $S_3$ and $\GL_2(\F_{23})$ orbit counts, Fermat Jacobi-sum blocks, and norm-open puncture counts cited in the text; all twelve pass with exit status~$0$:
\begin{quote}\small\ttfamily
rank-two-adelic-two-leg-hecke-stack-check.py,\\
rank-two-unfrozen-adelic-stack-check.py,\\
rank-two-eisenstein-ceiling-elliptic-adelic-check.py,\\
rank-two-collision-excursions-check.py,\\
rank-two-generic-diagonal-excursions-check.py,\\
rank-two-nygaard-closings-and-punctured-lattices-check.py,\\
rank-two-two-prime-witt-parameter-check.py,\\
rank-two-pointwise-bezout-and-horizontal-graphs-check.py,\\
rank-two-horizontal-graphs-and-arithmetic-descent-check.py,\\
rank-two-relative-curve-on-collision-models-check.py,\\
rank-two-leg-curves-and-frame-slices-check.py,\\
rank-two-rigidity-and-collision-links-check.py.
\end{quote}
These scripts are finite sanity checks only and do not verify infinite-tower descent, stack cohomology, or formal mechanization. No external human refereeing or proof-assistant formalization has been carried out for the results of this paper.

\section{Adelic Two-Leg Hecke Stacks: Rationality, All-Prime Descent, and Fusion}
\label{sec:adelic}

\secguide{This section analyses the split adelic $\GL_2$ modification stack at frozen primes and its unfrozen source-lattice refinement over $\cG^{\Z}$, proving local rationality of elementary returns, the $(u,v)$ neighbourhood obstruction to an all-prime stack, and the $K(p)$ vs.\ $\Gamma_0(p^2)$ obstruction to source-preserving fusion.}

\subsection{Frozen adelic returns and local rationality}
\label{subsec:frozen-adelic}

Fix distinct primes $p, q \neq 23$, set $S_0 = \{p, q\}$, $G = \GL_2$, $\A_f^{S_0} = \prod'_{r \notin S_0} \Q_r$, and
\[
  K^{S_0} = K_0(23) \times \prod_{r \notin S_0 \cup \{23\}} G(\Z_r), \qquad
  D^{S_0} = G(\A_f^{S_0})/K^{S_0},
\]
where $K_0(23) \subset G(\Z_{23})$ stabilizes the first coordinate line modulo~$23$. Let $\Gr^W_r$ denote the Bhatt--Scholze Witt vector affine Grassmannian of finite projective rank-two $W(k_r)$-lattices in $W(k_r)[1/r]^2$ on perfect $\F_r$-algebras~\cite[Theorem~1.1]{BS17}, and form the quotient stack
\begin{equation}
\label{eq:frozen-stack}
  \sS_{p,q} = \bigl[\, G(\Q) \backslash (\Gr^W_p \times \Gr^W_q \times D^{S_0}) \,\bigr].
\end{equation}
On the elementary Hecke span of colength-$(1,0)$ sublattices at $p$ and $q$ (identity away), a geometric point of the intersection with the Frobenius graph $\sigma = (\sigma_p, \sigma_q)$ consists of a rational matrix $\gamma \in G(\Q)$ and data $(L_p, L_q, x)$ satisfying
\begin{equation}
\label{eq:frozen-return}
  \gamma x = x, \qquad \gamma \sigma_r L_r \subset L_r \text{ of colength } 1 \quad (r = p, q).
\end{equation}
Valuations force $\det \gamma = \pm pq$; restricting to the positive-determinant component ($\det \gamma = pq$, excluding e.g.\ $\diag(-p,q)$) gives a disjoint union over rational conjugacy classes of
\[
  \bigl[\, G_\gamma(\Q) \backslash (X_{(1,0)}(\gamma)_p \times X_{(1,0)}(\gamma)_q \times (D^{S_0})^\gamma) \,\bigr],
\]
with $G_\gamma$ the centralizer and $X_{(1,0)}(\gamma)_r$ the affine Deligne--Lusztig locus $g^{-1}\gamma\sigma_r(g) \in K_r \diag(r,1) K_r$. Let $\cG(p,q)$ denote the integral groupoid of triples $(M, \gamma, \ell)$ where $M \cong \Z^2$, $\gamma \in \End(M)$ has $\det\gamma = pq$, and $\ell \subset M/23M$ is a $\gamma$-stable line.

\begin{proposition}[Local rationality and global equivalence]
\label{prop:local-rationality}
Let $r$ be any prime, $k = \overline{k}$ of characteristic $r$, $W = W(k)$, $K_W = W[1/r]$, and $b_0 \in \GL_2(\Q_r)$ with $v_r(\det b_0) = 1$.
\begin{enumerate}
\item Extension of scalars is a $G(\Q_r)$-equivariant bijection
\[
  \{ \text{lattices } M \subset \Q_r^2 : b_0 M \subset M \}
  \;\xrightarrow{\;\sim\;}\;
  \{ \text{lattices } \Lambda \subset K_W^2 : b_0 \sigma \Lambda \subset \Lambda \},
\]
where every inclusion has colength~$1$ in its respective discrete valuation ring. On any bounded perfect subfunctor at fixed $b_0$, the solution locus is a finite discrete set of rational points. (This describes the perfect functor and does not compute intersection multiplicities in a nonperfect or derived model.)
\item Globally, for distinct primes $p, q \neq 23$, the positive-determinant Frobenius--Hecke return groupoid~\eqref{eq:frozen-return} is equivalent (including stabilizers) to the integral groupoid $\cG(p,q)$. In particular, the two affine Deligne--Lusztig factors contribute local lattices once, not as additional independent local choices.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $t = \tr b_0$ and $\delta = \det b_0$. Rational lattices extend since $\sigma$ fixes $\Q_r$, and are recovered by intersecting with $\Q_r^2$.
\emph{Case $v_r(t) < 0$:} The scaled eigenvalue equation $z^2 - z + \delta/t^2 = 0$ has a simple root lifting~$1$, producing a rational eigenline of negative valuation whose extension intersects any putative $\Lambda$ in a rank-one lattice that cannot be $b_0\sigma$-stable; both sets are empty.
\emph{Case $v_r(t) = 0$:} The characteristic polynomial splits over $\Z_r$ with roots $\alpha, \beta$ of valuations $0$ and $1$. In rescaled rational eigenbasis $(e_1, e_2)$, any lattice has the form $\Lambda = W e_1 + W(e_2 + z e_1)$ with $\alpha\sigma(z) - \beta z \in W$. If $v_r(z) < 0$, then $v_r(\alpha\sigma(z)) = v_r(z) < v_r(\beta z) = v_r(z) + 1$, impossible; thus $z \in W$ and $\Lambda$ is split rational.
\emph{Case $v_r(t) \ge 1$:} The polynomial is Eisenstein. For a rational cyclic vector $v$, set $M_0 = \Z_r v + \Z_r b_0 v$ and $M_j = b_0^j M_0$; Cayley--Hamilton gives $M_{j+2} = r M_j$, and each $W M_j$ is a solution. For any solution $\Lambda$, choose maximal $j$ with $\Lambda \subset W M_j$. Modulo $r W M_j$ in the transported basis, $b_0 \sigma$ acts as $(x,y) \mapsto (0, x^r)$, whose sole invariant line is the image of $W M_{j+1}$. A one-dimensional image would contradict maximality of $j$; full image gives $\Lambda = W M_j$ by Nakayama's lemma. This holds including $r = 2$.

On a bounded perfect test at fixed $b_0$, only finitely many $\Z_r$-lattices lie between fixed bounding lattices, so every geometric point lands in a finite union of closed rational points; reducedness factors the family through that finite discrete union.

For~(2), apply~(1) at $p$ and $q$ to obtain rational local lattices $M_r \subset \Q_r^2$ at all primes $r$ (taking the away lattice from $x$), and intersect $M = \{ v \in \Q^2 : v \in M_r \text{ for all } r \}$. Choosing $a > 0$ with $a\Z_r^2 \subset M_r \subset a^{-1}\Z_r^2$ everywhere and applying the Chinese remainder theorem shows $M$ is a free $\Z$-lattice with completions $M_r$, $\gamma M \subset M$ of colength~$1$ at $p, q$ and unit elsewhere, and $\gamma\ell = \ell$ at~$23$. The inverse functor completes and extends to Witt rings, identifying rational basis changes with integral intertwiners.
\end{proof}

\begin{remark}[Matching trace, Eichler--Selberg, and the product-projector caveat]
\label{rem:matching-trace}
Let $\mathcal{S}_2 = S_2(\Gamma_0(23))$, $H = T_{23} J_0(23)$, and $\T = \Z_{23}[b]$ with $b = -T_2$, $b^2 - b - 1 = 0$ (unramified quadratic DVR at $23$; see~\cite[Theorems~9.1.9, 12.6.4]{RS}). Using \emph{arithmetic} Frobenius on the covariant Tate module $H$ (equivalently, geometric Frobenius on $H^1(X_0(23)_{\overline{\Q}}, \Lambda)$), setting $e = \frac{1}{2}\bigl(1 + \frac{1}{5}(2b-1)\otimes(2b-1)\bigr)$ on $H \otimes_{\Z_{23}} H$ cuts out the saturated rank-$8$ balanced tensor $H_2 = H \otimes_{\T} H$ inside rank~$16$, with trace $\tr((F_p, F_q) \mid H_2) = \sum_f a_p(f) a_q(f) = \tr(T_{pq} \mid \mathcal{S}_2)$.

Write $E(n)$ for the elliptic mass ($\sum_{t^2 < 4n}$ of reciprocal stabilizer orders on $\cG(p,q)$, $n = pq$). For each $t^2 < 4n$ with $D = t^2 - 4n$, an integral $\Z[F]$-lattice has multiplier order of index $f$ and discriminant $d = D/f^2 \equiv 0, 1 \pmod 4$. By the proper ideal-class classification and orbit--stabilizer (dividing by the full unit order $w(d)$ when counting all lines; in an integral basis of the overorder, $F$ is cyclic modulo~$23$ when $23 \nmid f$ and scalar when $23 \mid f$), we obtain
\[
  E(n) = \sum_{t^2 < 4n} \sum_{\substack{f^2 \mid D \\ d = D/f^2 \equiv 0,1\bmod 4}}
    \frac{h(d)}{w(d)}\, m(t, f), \qquad
  m(t, f) = \begin{cases} 1 + \bigl(\frac{D}{23}\bigr), & 23 \nmid f, \\ 24, & 23 \mid f, \end{cases}
\]
where $h(d)$ is the proper ideal class number. Comparing with the weight-$2$, level-$23$ Eichler--Selberg trace formula~\cite[Lemma~2.2]{CJMRVX24} (where $h_w(d)/2 = h(d)/w(d)$, the local root factor matches $m(t,f)$ since $23^2 \mid D$ gives a unique mod-$23^2$ lift $t/2$, and $n = pq$ is nonsquare) yields for every distinct pair $p, q \neq 23$:
\[
  \tr((F_p, F_q) \mid H_2) = \sigma_1(n) - \sum_{d \mid n} \min(d, n/d) - E(n),
\]
giving matching traces $-5, 6, -10$ at $(2,3), (2,5), (3,5)$ (vs.\ external traces $0, 2, 0$). The unrestricted fixed groupoid $\cG(p,q)$ has infinitely many hyperbolic components with infinite unit stabilizers and no finite groupoid mass; restricting~\eqref{eq:frozen-stack} to the rational subdiagram $B\Gamma_0(23)^\pm$ recovers the same matching column via shifted parabolic cohomology $H^1_{\parco}(\Gamma_0(23)^\pm)$ (using~\cite[Theorem~3.3.1]{Wie05} and the $\det = -1$ involution), which is a $2$-dimensional parabolic Hecke module rather than an $8$-dimensional $\Pi^2$-representation. This restriction does \emph{not} assert equality of cohomology with the original ind-quotient $\sS_{p,q}$ and does not give a Lefschetz formula on the full mixed-characteristic quotient. Crucially, the matching trace column alone cannot certify a non-product geometric origin, because the external product $B\Pi \times B\Pi$ equipped with the projected coefficient $e(H \boxtimes H)$ already realizes it. Conversely, if an independent continuous $23$-adic $\Pi^2$-representation matched the trace formula at every distinct pair $(p,q)$, Chebotarev density and Brauer--Nesbitt would identify its characteristic-zero semisimplification with $H_2$, presupposing the two continuous actions.
\end{remark}

\subsection{Prime deletion, the $(u,v)$ neighbourhood obstruction, and fusion}
\label{subsec:unfrozen-obstructions}

Over $B = \cG^{\Z}$ with~\textup{(V$'$)}, write $D_i = A/I_{i,c_i}$ for the strictly henselian local leg quotients. In the one-leg tower $R^{(i)}$ with zero-section ideal $J_0$ (Section~\ref{subsec:preliminaries}), let $N(p)$ and $N(0)$ be strict henselizations at $(J_0, p)$ and $J_0$; there is a legitimate separated model arrow
\begin{equation}
\label{eq:prime-deletion}
  N(p) \times N(q) \longrightarrow N(0) \times N(q)
\end{equation}
along which $p$ becomes a unit on the first factor while $q$ stays a nonunit on the second. Replacing $p$ by any other prime $p' \neq p, q, 23$ gives a second arrow into the \emph{same} target $N(0) \times N(q)$, blocking any functorial discrete prime label on all of $\cG^{\Z}$. Moreover, an open Witt step at $p$ admits no arrow-preserving rational index-$p$ replacement fixing the standard endpoint when the $p$-fibre vanishes:

\begin{proposition}[Nonsplit-torus obstruction to open-step retraction]
\label{prop:nonsplit-torus}
For distinct primes $p, q \neq 23$, there is no map $\PP^1(\overline{\F}_p) \to \PP^1(\F_p)$ equivariant for the principal congruence subgroup $\Gamma(23q) \subset \SL_2(\Z)$ acting through $\SL_2(\F_p)$.
\end{proposition}

\begin{proof}
Choose a norm-one element of $\F_{p^2}^\times \setminus \F_p^\times$; its multiplication matrix lies in $\SL_2(\F_p)$, fixes a geometric eigenline in $\PP^1(\overline{\F}_p)$, and fixes no line in $\PP^1(\F_p)$ (including $p = 2$). By strong approximation (Chinese remainder theorem and elementary generation of $\SL_2$ over $\F_p, \F_q, \F_{23}$), lift it to $\Gamma(23q) \subset \SL_2(\Z)$. An equivariant map would send its fixed geometric eigenline to a fixed rational line, a contradiction.
\end{proof}

To repair the individual prime-deletion arrow~\eqref{eq:prime-deletion} on open flags, retain the constant adelic source stack across \emph{all} primes:
\[
  \sL = \bigl[\, \GL_2(\Q) \backslash \GL_2(\A_f) / K \,\bigr], \qquad
  K = K_0(23) \times \prod_{r \neq 23} \GL_2(\Z_r),
\]
equivalently the stack of integral rank-two lattices $M$ with a line $\ell \subset M/23M$. For each $r \neq 23$ and $i \in \{1,2\}$, put $R_{i,r} = (D_i/r D_i)^{\perf}$ (which is $0$ if $r \in D_i^\times$, and nonzero local otherwise) and $\Lambda_{i,r} = M_r \otimes_{\Z_r} W(R_{i,r})$. Define the pointwise model groupoid $\cU_{\pt}(A)$ to consist of $(M, \ell)$ together with, for each active pair $(i,r)$, an independent direct-summand flag
\begin{equation}
\label{eq:unfrozen-flags}
  \cL_{i,r} / r\Lambda_{i,r} \;\subset\; (M/rM) \otimes_{\F_r} R_{i,r}
\end{equation}
(and the unique empty datum when $R_{i,r} = 0$). Specialization along any model arrow $A \to A'$ preserves $(M,\ell)$ and transports or forgets each flag cleanly. For every \emph{finite} set $\Sigma$ of primes away from $23$, the truncated construction defines a genuine stack $\cU_\Sigma \to \sL$ over $\cG^{\Z}$, forming a pro-system $(\cU_\Sigma)_\Sigma$ whose levelwise pullback to any model $A$ stabilizes to $\cU_{\pt}(A)$ once $\Sigma$ contains the at most two active primes. Nevertheless, no single all-prime stack exists:

\begin{theorem}[No all-prime stack: the $(u,v)$ neighbourhood obstruction]
\label{thm:no-all-prime-stack}
There is no stack $\cU \to \sL$ over $B = \cG^{\Z}$ whose geometric fibres and maps to $\sL$ agree with the pointwise groupoids $\cU_{\pt}(A)$ and all integral lattice automorphisms at every model $A$.
\end{theorem}

\begin{proof}
Fix the standard lattice $\Z^2$ with level line $\F_{23} e_1$ and consider the two level-preserving integral unipotents
\[
  u = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}, \qquad
  v = \begin{pmatrix} 1 & 0 \\ 23 & 1 \end{pmatrix} \in \Gamma_0(23).
\]
Inside the topos $B$, form the subterminal assertion $U_{u,v}$ that there exists locally an object of $\cU$ lying over $(\Z^2, \F_{23} e_1)$ and admitting lifts of \emph{both} automorphisms $u$ and $v$ over that identification. Because $U_{u,v}$ is the image of a finite diagram of objects, isomorphisms, and equations in the stack $\cU$, inverse image to any point preserves $U_{u,v}$: at a model $A$, it holds if and only if there is a flag tuple in $\cU_{\pt}(A)$ fixed by both $u$ and $v$.

Pull $U_{u,v}$ back along the one-leg arithmetic slice $S_{\et} \to B$ obtained by restricting the separated arithmetic piece $t \colon S_{\et} \times S_{\et} \to U$ of~\cite{Duc26-twoleg} (Section~\ref{subsec:preliminaries}) to a fixed geometric generic point in the second coordinate. Over the geometric generic point $\bar\eta$ of $S$, no prime is active, so the flag tuple is empty and both $u$ and $v$ lift trivially. Over every closed point $r \neq 23$ of $S$, the first-slot flag is a required line in $\PP^1(\overline{\F}_r)$; modulo $r$, the unique invariant line of $u$ is $\langle e_1 \rangle$ and the unique invariant line of $v$ is $\langle e_2 \rangle$ (since $23 \in \F_r^\times$, including $r = 2$), so no flag is fixed by both. Every subterminal of $S_{\et}$ corresponds to an open subset of $S$ (the union of images of \'etale opens on which it holds). No open subset of $S = \Spec\Z[1/23]$ contains the generic point and no closed point, a contradiction.
\end{proof}

At a repeated prime $p$, one must also distinguish two independent source flags $(\cL_1, \cL_2)$ on the same lattice $M_p$ from an ordered length-two convolution chain $M_p \supset M_1 \supset M_2$:

\begin{proposition}[No source-preserving fusion isomorphism]
\label{prop:no-fusion-iso}
Fix a prime $p \neq 23$, a common perfect residue ring of characteristic $p$, and the fixed integral source stack $\sL$. There is no isomorphism of stacks over $\sL$ intertwining the two independent source flags~\eqref{eq:unfrozen-flags} at $p$ with the ordered length-two convolution $M_p \supset M_1 \supset M_2$ starting at $M_p$.
\end{proposition}

\begin{proof}
On $M_p = \Z_p e_1 + \Z_p e_2$ with level line $\F_{23} e_1$, the principal congruence subgroup $K(p) = \ker(\GL_2(\Z_p) \to \GL_2(\F_p))$ is normal and acts trivially on every pair of independent lines in $M_p/pM_p$ (and their Witt extensions). Consider the cyclic chain
\[
  M_1 = \Z_p e_1 + p\Z_p e_2, \qquad M_2 = \Z_p e_1 + p^2 \Z_p e_2,
\]
and the global integral matrix
\[
  g = \begin{pmatrix} 1 & 0 \\ 23p & 1 \end{pmatrix} \in \Gamma_0(23) \cap K(p).
\]
Then $g$ acts trivially on the independent flag pair and preserves $M_1$, yet $g e_1 = e_1 + 23p e_2 \notin M_2$ because $p \nmid 23$, so $g$ moves $M_2$ (the stabilizer of the cyclic chain modulo $p^2$ is $\Gamma_0(p^2)$, which does not contain $K(p)$). The same holds after Witt scalar extension at every retained prime $p \neq 23$. Hence no morphism over $\sL$ preserving frame changes can intertwine the two moduli.
\end{proof}

\begin{remark}[Middle-lattice span and repeated-prime traces]
\label{rem:middle-lattice}
Changing which vertex is fixed avoids Proposition~\ref{prop:no-fusion-iso} on the rational locus: $(M, \cL_1, \cL_2) \leftrightarrow (M_0 = p^{-1}\cL_1 \supset M_1 = M \supset M_2 = \cL_2)$ is a canonical equivalence of ordered chains with shared \emph{middle} vertex, producing the composed rational span $T_p^2 = T_{p^2} + p \cdot 1$ (since $p M_0$ has $p+1$ intermediates while each cyclic index-$p^2$ sublattice has $1$; cf.~\cite[Proposition~9.4.1]{RS}). On the rational parabolic realization $H^1_{\parco}(\Gamma_0(23)^\pm)$ this reproduces the matching repeated-prime traces $\tr(T_p^2 \mid \mathcal{S}_2) = 3, 10, 12$ at $p = 2, 3, 5$ (vs.\ external traces $1, 0, 4$). However, over a geometric Witt ring with fixed rational middle lattice and $\gamma = pI$, the closing equation $M_2 = \gamma\sigma M_0$ becomes $\cL_2 = \sigma \cL_1$, which admits arbitrary non-rational geometric lines $\cL_1$, breaking Proposition~\ref{prop:local-rationality} at length two.
\end{remark}

\section{A Constant-Group Tate Criterion and Its Hypothesis Boundary}
\label{sec:rationality}

\secguide{This section proves the exact cohomological ceiling for closing stacks decomposing into constant-group quotients with Tate-split equivariant fibres, computes the full stabilizer cohomology of the squarefree return stack $\cR_T$, and gives the cubic counterexample $t^3 - t - 1$ demonstrating why rationality of the source alone does not suffice.}

\subsection{The constant-group Tate criterion}
\label{subsec:rat-triv}

On $\cU_\Sigma$, imposing the positive-determinant Witt Frobenius closing $\cL_{i,r} = \gamma \sigma_r \Lambda_{i,r}$ at every active prime $r \in T \subseteq \Sigma$ (with $n = \prod_{r \in T} r$, empty product~$1$) forces $\gamma \in A_n = \{ \gamma \in M_2(\Z) : \det\gamma = n,\; \gamma_{21} \equiv 0 \pmod{23} \}$ and identifies the closing stack on that activity stratum with the constant conjugation quotient
\begin{equation}
\label{eq:return-stack}
  \cR_T = [A_n / \Gamma]_{\conj} \simeq \coprod_{[\gamma]} B Z_\Gamma(\gamma),
  \qquad \Gamma = \Gamma_0(23)^\pm.
\end{equation}
More generally, we have the following sufficient criterion for trivial or Tate cohomology:

\begin{theorem}[Constant-group Tate criterion and cohomology of $\cR_T$]
\label{thm:rationality-triviality}
Suppose a geometric closing stack decomposes as a disjoint union $\coprod_\alpha [Y_\alpha / G_\alpha]$ with constant discrete groups $G_\alpha$, such that:
\begin{enumerate}
\item the arithmetic transports fix the index set, the groups $G_\alpha$, and their action arrows; and
\item the $G_\alpha$-equivariant complexes of $Y_\alpha$ split as direct sums of trivial complexes with Tate twists, compatibly with arithmetic transport.
\end{enumerate}
Then ordinary cohomology of the closing stack is the product over $\alpha$ of the corresponding twisted group cohomologies of $G_\alpha$, with trivial (when $Y_\alpha = \mathrm{pt}$) or pure Tate arithmetic action in every degree.

In particular, for the squarefree return stack $\cR_T = [A_n/\Gamma]_{\conj}$ ($n > 1$ squarefree) with coefficients $\Lambda = \Z_{23}$, letting $\cH_n = \{ [\gamma] : (\tr\gamma)^2 - 4n > 0 \text{ nonsquare} \}$ denote the real-quadratic strata:
\begin{equation}
\label{eq:return-cohom}
  H^0(\cR_T, \Lambda) = \prod_{[\gamma]} \Lambda, \qquad
  H^1(\cR_T, \Lambda) = \prod_{[\gamma] \in \cH_n} \Hom(Z_\Gamma(\gamma), \Lambda), \qquad
  H^{j \ge 2}(\cR_T, \Lambda) = 0,
\end{equation}
where each factor in $H^1$ is free of rank~$1$, infinitely many factors are nonzero, and both partial coefficient Frobenii act as the identity on the entire cochain complex.
\end{theorem}

\begin{proof}
The simplicial nerve of $\coprod_\alpha [Y_\alpha / G_\alpha]$ computes ordinary cohomology as the product over $\alpha$ of the group cochain complexes of $G_\alpha$ with coefficients in the equivariant cohomology of $Y_\alpha$. By hypothesis~(1) and~(2), arithmetic transport acts on each simplicial degree solely through the Tate twists on $Y_\alpha$ (trivially when $Y_\alpha = \mathrm{pt}$).

For $\cR_T$ in~\eqref{eq:return-stack}, every $Y_{[\gamma]} = \mathrm{pt}$ and every $\gamma \in A_n$ is fixed by Witt coefficient Frobenius. The centralizer $Z_\Gamma(\gamma)$ consists of the level-preserving units of the multiplier order of $\gamma$: it is finite of order prime to~$23$ in the imaginary-quadratic and split cases (contributing only $H^0 = \Lambda$ and $H^{\ge 1} = 0$ over $\Lambda = \Z_{23}$), and is infinite cyclic times prime-to-$23$ finite torsion in the real-quadratic case $[\gamma] \in \cH_n$ (contributing $H^0 = \Lambda$, $H^1 = \Hom(Z_\Gamma(\gamma), \Lambda) \cong \Lambda$, and $H^{\ge 2} = 0$). Infinitely many real-quadratic classes occur via companion matrices of trace $n + 1 + 23k$ for large $k$ (whose eigenvalue $1 \bmod 23$ supplies a stable line, moved to $\langle e_1 \rangle$ by $\SL_2(\Z) \twoheadrightarrow \SL_2(\F_{23})$). For $n = 1$, the same classification applies to distinct roots, plus the two scalar components $\pm I$ with $H^0 = \Lambda$ and $H^1 = \Lambda^2$ (by Lemma~\ref{lem:farey-cochains} applied to $V = \Lambda$) and repeated-root unipotent components contributing one $H^1$-generator.
\end{proof}

\begin{remark}[Three consequences: no Eichler--Selberg cusp count, length-two variant, and no strict prime deletion]
\label{rem:return-caveats}
First, each real-quadratic component in~\eqref{eq:return-cohom} has alternating rank $1 - 1 = 0$, so real-quadratic $H^1$ does \emph{not} produce the Eichler--Selberg cusp correction $-\sum_{d\mid n} \min(d, n/d)$ of Remark~\ref{rem:matching-trace}. Second, in the ordered length-two variant at a repeated prime $p$ ($\gamma \sigma P = P_2$, $\gamma \in A_{p^2}$), the fibre $Y_\gamma$ is $\mathrm{pt}$ when $\gamma M \not\subset pM$ and $\PP^1$ when $\gamma M = pM$, which still satisfies Theorem~\ref{thm:rationality-triviality} and adds only Tate twists $(-1)$. Third, no strict moving return stack over $B$ can transport $\cR_{\{p,q\}}$ along~\eqref{eq:prime-deletion} to $\cR_{\{q\}}$, because $\det\gamma$ would have to equal both $pq$ and $q$. Relaxing to recorded inactive defects yields $\coprod_{n \mid \prod_{r\in \Sigma} r} B_n \times [A_n/\Gamma]$, where incoming $(p,q)$ and $(p',q)$ summands land in disjoint components with orthogonal idempotents.
\end{remark}

\subsection{Necessity of excluding extra cover conditions}
\label{subsec:cubic-counterexample}

Rationality of the source plane and its return matrix alone does \emph{not} imply Theorem~\ref{thm:rationality-triviality} if extra incidence or cover conditions are permitted on the flag space:

\begin{counterexample}[The cubic $t^3 - t - 1$ flag condition]
\label{cex:cubic}
Over $S = \Spec\Z[1/23]$, consider a rational framed rank-two plane with identity return together with a preserved flag $[1 : t]$ satisfying $t^3 - t - 1 = 0$. Both the source lattice and the return matrix are rational, yet the three flags form the finite \'etale $S_3$-cubic of discriminant~$-23$. The Galois image is all of $S_3$ (containing a $3$-cycle from irreducibility modulo~$2$ and a transposition from the nonsquare discriminant~$-23$), so its geometric $H^0$ contains the irreducible $2$-dimensional augmentation representation $V$ of $S_3$. Allowing scalar frame automorphisms merely tensors with $H^*(B\G_m)$. Moreover, $V$ passes both the splitting-prime test ($\tr(\id \mid V) = 2$) and the matrix-span test: in the basis $e_1 - e_3, e_2 - e_3$, the four elements $\id, (12), (23), (123) \in S_3$ span all four matrix directions in $\End(V)$ (with flattened $4 \times 4$ determinant $\pm 3$, a unit modulo~$23$). This counterexample explicitly inserts the cubic cover as input; it shows that Hypothesis~(2) of Theorem~\ref{thm:rationality-triviality} is genuinely needed and that rationality of the source alone does not force trivial or Tate cohomology.
\end{counterexample}

\section{The Tate Ceiling, Two-Leg Excursions, and the Chebotarev Splitting Obstruction}
\label{sec:tate-excursions}

\secguide{This section proves the Tate ceiling for constant lattices with bounded Witt flags, computes the two-leg residue and generic-grid excursions ($1 + p^{a-b}$ and $1 + \tau(g)\tau(h)^{-1} \mapsto 5/3$), records the elliptic-moduli descent and product-control boundaries, and establishes the Chebotarev splitting-prime obstruction against global $F_p^2 = -p$ laws.}

\subsection{The Tate ceiling for constant lattices and bounded Witt flags}
\label{subsec:tate-ceiling}

Keep $B = \cG^{\Z}$ with~(V$'$), $\Gamma = \Gamma_0(23)^\pm$, and $\Lambda = \Z_{23}$.

\begin{theorem}[Tate ceiling for constant lattices plus bounded Witt flags]
\label{thm:tate-ceiling}
Form any diagram over $B\Gamma$ built from finitely many split rank-two closed Witt Schubert bounds $\Gr^W_{\le (n,0)}$, products, iterated elementary convolutions, and projections forgetting independent proper factors (including a single combined bound for a fused leg), with constant coefficients $\Lambda$. Then on every arithmetic fibre:
\begin{enumerate}
\item For a single closed Schubert bound $(n,0)$, the cohomology is
\[
  H^{2j}(\Gr^W_{\le(n,0)}, \Lambda) = \Lambda(-j) \quad (0 \le j \le n), \qquad
  H^{2j+1}(\Gr^W_{\le(n,0)}, \Lambda) = 0,
\]
with trivial action of $\Gamma$; the same pure Tate splitting holds for products, elementary convolutions, and forgetful pushforwards ($R\pi_! \Lambda = \Lambda \oplus \Lambda(-1)[-2]$ for deleting an elementary flag).
\item Since $\operatorname{cd}_{23}(\Gamma) \le 1$, the descent spectral sequence for $B\Gamma$ degenerates in every degree $k$ into
\[
  \bigoplus_{a \in \{0,1\}} H^a(\Gamma, \Lambda) \otimes_\Lambda H^{k-a}_{\mathrm{flag}},
\]
with trivial arithmetic action on $H^a(\Gamma, \Lambda)$ and pure Tate action on $H^{k-a}_{\mathrm{flag}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Translate by a central power of $p$ to the bound $(n,0)$. The open cyclic colength-$n$ locus in $\Gr^W_{\le(n,0)}$ parametrizes primitive rows of length~$2$ over $W_n$ up to units~\cite{BS17}; reduction to the first Witt coordinate exhibits it as an $\A^{n-1}$-bundle over $\PP^1$ (trivial on each standard chart). Its closed complement is $\{L \subset p M_W\} \cong \Gr^W_{\le(n-2,0)}$ (empty for $n = 1$). Induction on $n$ via the open--closed localization sequence yields $H^{2j} = \Lambda(-j)$ for $0 \le j \le n$ and $H^{2j+1} = 0$, with $\Gamma$ acting by degree-$1$ linear automorphisms on each $\PP^1$ base and top compact fibre class. Iterated elementary convolution is a tower of $\PP^1$-bundles, splitting equivariantly by the projective bundle formula~\cite[Theorem~23.2]{Mil13}, and products follow by K\"unneth.

For~(2), $\PSL_2(\Z) = C_2 * C_3$ acts on the Farey tree with finite stabilizers of orders $2$ and $3$, both prime to~$23$; passing through the central sign and $\det = -1$ gives $\operatorname{cd}_{23}(\Gamma) \le 1$. Because $H^*_{\mathrm{flag}}$ is concentrated in even degrees, only one column of the two-column descent spectral sequence survives in each total degree $k$.
\end{proof}

\begin{remark}[Sharpness of the allowed flag operations]
\label{rem:tate-scope}
The hypotheses of Theorem~\ref{thm:tate-ceiling} are sharp: if one allows Frobenius incidence cuts outside the listed operations (for example, the locus $\{\sigma^2 \cL = \cL,\; \sigma \cL \neq \cL\}$ at two separated slots above~$2$), the resulting degree-$0$ cohomology acquires a class on which each Frobenius acts by~$-1$, already escaping the pure Tate ceiling.
\end{remark}

\begin{remark}[Two boundaries: operator nonvanishing and elliptic moduli]
\label{rem:elliptic-and-D}
First, on a separated $(2,2)$ pair with transports $A_1, A_2$, the Eichler--Shimura difference operator $D = (A_1 + 2 A_1^{-1}) - (A_2 + 2 A_2^{-1})$ vanishes on a single minuscule step per leg, yet on bidegree $(2j, 2k)$ has eigenvalue $2^j + 2^{1-j} - 2^k - 2^{1-k}$, which equals $3/2$ (a $23$-adic unit) already for the top class of $\Gr^W_{\le(2,0)}$ times the unit of leg two. Thus $D$ is not identically zero on pure Tate input, and a \emph{proper} kernel of $D$ alone cannot certify cuspidality. Second, importing elliptic moduli $\sY_0(23)$ with constant-source level-$N$ frames ($N$ prime to $\Sigma$) gives genuine finite-level stacks over the appropriate opens, and on level~$1$ interior cohomology $W = V \boxtimes V$ ($V = H^1(X_0(23)_{\overline{\Q}}, \Lambda)$, $\rk W = 16$) both $e = 1 - D^2/5$ and the shared-kernel formula $e = (U_{\mathrm{op}}+1)(4-U_{\mathrm{op}})/5$ ($U_{\mathrm{op}} = 3 P C_2 = T_2 \boxtimes T_2$, generic fibre only; the active characteristic-$p$ correspondence has no set of $p+1$ geometric kernels) cut out the saturated rank-$8$ matching summand $eW$ (with an additional orthogonal copy $JW$ inside the $68$-dimensional level-$2$ shared space $(V_2 \boxtimes V_2)^{\Delta S_3}$). However, full simultaneous infinite Tate frames fail descent on the generic \'etale slice: the Weil-pairing ratio in $\Z_\ell(1)_1 \otimes \Z_\ell(1)_2^\vee$ is invariant under isomorphisms, so an open stabilizer in the discrete Galois stalk~\cite[Tag~04JI]{Stacks} would force the $\ell$-adic cyclotomic character to have open kernel, impossible. Moreover, both constructions of $eW$ factor through $B\Pi \times B\Pi$ and do not derive the modular representation from the modification stack.
\end{remark}

\subsection{Two-leg excursions at residue faces and generic diagonals}
\label{subsec:excursions}

Even with constant coefficients, retaining the full flag resolution over a scalar endpoint produces a genuine two-leg contraction whose scalar values are nevertheless sums of products of one-leg Tate characters:

\begin{proposition}[Residue-face and generic-diagonal excursions]
\label{prop:excursions}
Let $\Lambda = \Z_{23}$ and equip the second leg with its dual twisted by $\Lambda(1)$ (sending $h_2 \mapsto 1^\vee$, $1 \mapsto -h^\vee$) and ordinary trace evaluation.
\begin{enumerate}
\item \emph{Residue face:} At a common residue prime $p \neq 23$, let $\pi \colon Y \to X = \Gr^W_{\le(2,0)}$ be the two-step Witt flag resolution with exceptional line $E$ over the scalar endpoint $z = p P$, and $K = R\pi_* \Lambda$. Then $H^*(X, K) = \Lambda[x, y]/(x^2, y^2)$ (where $x, y$ are the two quotient Chern classes), with exceptional class $d = y - x$. Setting $C(1) = d$ and $B_0(v) = -\int_E v|_E$ gives $B_0 C = 2$. Transporting $H^*(X, K)$ along the transverse arrow via the chosen finite-field embedding torsor comparison yields, on any spectator coefficient module $M_{\mathrm{spec}}$ for $\Gamma$, the excursion
\[
  S(F^a, F^b) = (1 + p^{a-b})\,\id \quad \text{on } H^*(\Gamma, M_{\mathrm{spec}}),
\]
taking values $(3, 3/2, 5)$ at $p = 2$ for $(F,1), (1,F), (F, F^{-1})$. Plain constant endpoint cohomology $H^*(X, \Lambda)$ has rank~$3$ (spanned by $1, x+y, xy$) and misses the alternating line $y - x$.
\item \emph{Generic mark grid:} On the generic collision diagram $C_= \leftarrow C \to N_1 \times N_2$ (with $C = (R_{\Z})_Q^{\sh}$ and $C_=$ the equal-mark one-leg ring with common ideal $I = (t)$), let $Z = Y \times_X Y = \Delta Y \cup (E \times_D E)$ be the two-intermediate square over the colength-$2$ endpoint bound $X$. Its cohomology has even ranks $(1, 3, 2)$ in degrees $(0, 2, 4)$, spanned in degree~$2$ by $x, x', u = x+y$. The creation $c(1) = x' - x$ and contraction $b_0(\alpha h + \beta h') = \beta - \alpha$ on $E \times E$ satisfy $b_0 c = 2$ and remain nonzero on an explicit full-tail grid family over $U_{\mathrm{aff}} = (\PP^1 \times \PP^1) \setminus \Delta$. Under the specified comparison $(1, x, x', xx') \mapsto (1, h_1, h_2, h_1 h_2)$ to $N_1 \times N_2$ via the two $\mu_{23^\infty}$-torsors, we obtain for all $(g, h) \in \Pi^2$:
\[
  S(g, h) = 1 + \tau(g)\tau(h)^{-1},
\]
where $\tau \colon \Pi \to \Z_{23}^\times$ is the character of $\Lambda(-1)$ ($\tau(F_r) = r$). In particular,
\[
  S(F_2, F_3) = \frac{5}{3}, \qquad S(F_3, F_2) = \frac{5}{2}, \qquad S(c_\infty, 1) = 0.
\]
(In both~\textup{(1)} and~\textup{(2)}, the identification $(1, x, y, xy) \mapsto (1, h_1, h_2, h_1 h_2)$ is a \emph{specified} comparison of the labelled summand via the finite-field or $\mu_{23^\infty}$ torsors; it does not assert a cospecialization theorem for arbitrary sheaves on $B$ or invertibility on the cohomology of the entire grid.)
\item \emph{Genuine coupling vs.\ Tate ceiling:} In both~(1) and~(2), the intermediate projector $X \mapsto \frac{1}{2}\tr(X)I$ does not commute with left multiplication by a nonscalar Frobenius $F$, so it is not a polynomial in the independent transports; nevertheless, the excursion values are sums of products of one-leg Tate characters, and independent translates of the identity span only the $2$-dimensional diagonal subalgebra (never rank~$4$).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), if $Q_1 = P/P_1$, $Q_2 = P_1/P_2$, and $K_1^{\mathrm{ker}} = \ker(P/pP \to Q_1)$, multiplication by $p$ fits $P_1/pP_1$ into $0 \to Q_1 \to P_1/pP_1 \to K_1^{\mathrm{ker}} \to 0$ with $c_1(K_1^{\mathrm{ker}}) = -x$. The projective bundle formula~\cite[Theorem~23.2]{Mil13} gives $H^*(X, K) = \Lambda[x,y]/(x^2,y^2)$ with $\int_Y xy = 1$. On $E$, $Q_2|_E = K_1^{\mathrm{ker}}$ gives $y|_E = -x|_E$ and class $d = y - x$, so $-\int_E (y-x)|_E = 2$. Under the dual identification, $h_2 - h_1$ represents $\id$ and $B_0$ is trace; $(F^a, F^b)$ carries $h_2 - h_1$ to $h_2 - p^{a-b} h_1$, whose trace is $1 + p^{a-b}$. The cone of $\Lambda_X \to K$ is $i_{z*} \Lambda(-1)[-2]$, leaving rank~$3$ for $H^*(X, \Lambda)$.

For~(2), working modulo $t^2$ over $D = C_=/I$, the closed cover $Z = \Delta Y \cup (E \times_D E)$ intersects along $\Delta E$, onto which restriction from either component is surjective in cohomology; the Mayer--Vietoris sequence yields ranks $1, 3, 2$ in degrees $0, 2, 4$ and zero in odd degrees. Since $x' - x$ vanishes on $\Delta Y$ and restricts to $h' - h$ on $E \times E$, $b_0 c = 2$. On $U_{\mathrm{aff}} = (\PP^1 \times \PP^1) \setminus \Delta$, the splitting $\cL_1 \oplus \cL_2$ defines full-tail grids $\cL_1 \otimes J_{1,m} \oplus \cL_2 \otimes J_{2,n}$ with $x' - x = -2x \neq 0$. Transporting along $C_= \leftarrow C \to N_1 \times N_2$ via the chosen $\mu_{23^j}$-torsor comparison sends $x' - x \mapsto h_2 - h_1$, which $(g, h) \in \Pi^2$ sends to $h_2 - \tau(g)\tau(h)^{-1} h_1$, giving trace $1 + \tau(g)\tau(h)^{-1}$.

For~(3), $X \mapsto \frac{1}{2}\tr(X)I$ maps $FI$ to $\frac{1}{2}\tr(F)I$, whereas left multiplication by $F$ sends the projected identity $I$ to $F \neq \frac{1}{2}\tr(F)I$ whenever $F$ is nonscalar. Yet on $\diag(1, \tau)$, translates lie inside the $2$-dimensional diagonal matrices.
\end{proof}

\subsection{The Farey cochain formula, the Drinfeld-curve plane, and the Chebotarev splitting obstruction}
\label{subsec:chebotarev-obstruction}

To compute cohomology of the shared lattice group $\Gamma = \Gamma_0(23)^\pm$ with arbitrary finite-dimensional $\Lambda$-coefficients (including the $n = 1$ scalar components of Theorem~\ref{thm:rationality-triviality} and the Drinfeld-curve plane below), we record the exact Farey tree resolution:

\begin{lemma}[Farey cochain formula for $\Gamma = \Gamma_0(23)^\pm$]
\label{lem:farey-cochains}
Let $V$ be a finite-dimensional $\Lambda$-module ($\Lambda = \Z_{23}$) with a $\Gamma$-action commuting with the partial Frobenii, set $V_+ = V^{\langle -I \rangle}$, and put $A = \diag(1,-1)$, $B' = \bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr) \in \GL_2(\Z)$ (acting via the simultaneous frame action on $V$). Then $H^0(\Gamma, V) = V^\Gamma$, $H^{j \ge 2}(\Gamma, V) = 0$, and in the Grothendieck ring of commuting Frobenii,
\begin{equation}
\label{eq:farey-formula}
  [H^1(\Gamma, V)] = [V^\Gamma] + 3[V_+] - [V_+^A] - [V_+^{B'}].
\end{equation}
In particular, for $V = \Lambda$ with trivial action, $H^0(\Gamma, \Lambda) = \Lambda$ and $H^1(\Gamma, \Lambda) \cong \Lambda^2$.
\end{lemma}

\begin{proof}
Divide out $\langle -I \rangle$ after taking invariants $V_+$ (order~$2$ is invertible in $\Lambda$). On the Farey tree (vertices for sides and triangles, edges for incidences), $\mathrm{PGL}_2(\Z)$ acts transitively on edges with stabilizers of orders $4, 6, 2$ on the side $\{0,\infty\}$ and triangle $\{0,1,\infty\}$ (generated by $A, B'$, by the $S_3$-permutation of $\{0,1,\infty\}$, and by $B'$ respectively). Restricting to $\Gamma/\{\pm I\}$ of index~$24$ via the $24$ cosets $\PP^1(\F_{23})$, each reflection fixes $2$ cosets while the rotations of orders $2$ and $3$ fix none (since $-1$ and $-3$ are nonsquares modulo~$23$), and no two distinct reflections in one stabilizer share a fixed coset. This yields $5$ free orbits plus $1$ orbit each for $A$ and $B'$ on sides, $3$ free orbits plus $2$ orbits of type $B'$ on triangles, and $11$ free orbits plus $2$ orbits of type $B'$ on edges. Hence the two-term Farey cochain complex has
\[
  C^0 = 8 V_+ \oplus V_+^A \oplus 3 V_+^{B'}, \qquad
  C^1 = 11 V_+ \oplus 2 V_+^{B'},
\]
with all stabilizer orders dividing $6$ (invertible in $\Lambda$). Taking Euler characteristics gives $[H^1] - [H^0] = [C^1] - [C^0] = 3[V_+] - [V_+^A] - [V_+^{B'}]$, proving~\eqref{eq:farey-formula}. For $V = \Lambda$, $\rk H^1 = 1 + 3 - 1 - 1 = 2$.
\end{proof}

Replacing constant flag coefficients on $\Omega_p = \PP^1 \setminus \PP^1(\F_p)$ by the finite \'etale Drinfeld cover
\[
  Y_p \colon (x y^p - y x^p)^{p-1} = -1 \;\longrightarrow\; \Omega_p
\]
breaks the Tate ceiling locally: each of the $p - 1$ smooth projective compactified components $X Y^p - Y X^p = c Z^{p+1}$ ($c^p = -c$) has tangent divisor $p[P] + [P^{(p^2)}]$ at every point $P$, forcing $F^2 = -p$ on the cuspidal interior space $W_p = \im(H_c^1(Y_p) \to H^1(Y_p)) = \bigoplus_c H^1(\overline{Y}_{p,c})$. At $p = 2$, $W_2 = s \otimes U_{\mathrm{Dr}}$ where $s$ is the sign character of $\GL_2(\F_2) \cong S_3$ and $U_{\mathrm{Dr}}$ is a rank-$2$ plane with $F^2 = -2$. Using Lemma~\ref{lem:farey-cochains} and the diagonal class of $Y_2$, the interior excursion is $S(F^a, F^b) = \tr(F^{a-b} \mid U_{\mathrm{Dr}})\,\id$, taking values $(0, 0, -4)$ for $(F,1), (1,F), (F, F^{-1})$ (and compact alternating trace $(0, -3/2, 6)$). However, this local non-Tate law cannot extend globally:

\begin{theorem}[Chebotarev splitting obstruction to $F_p^2 = -p$]
\label{thm:chebotarev-obstruction}
There is no nonzero continuous $23$-adic (or $\F_{23}$-linear) representation $\rho$ of $\Pi = \pi_1^{\et}(\Spec\Z[1/23])$ satisfying $\rho(F_p)^2 = -p I$ for almost all primes $p$. In rank two, the same holds for the condition $\tr(\rho(F_p)) = 0$ at almost all primes (applied to $\rho \otimes \eta$, this covers all scalar twists).
\end{theorem}

\begin{proof}
Suppose $\rho \colon \Pi \to \GL_n(\Q_{23})$ ($n \ge 1$) is continuous and satisfies $\rho(F_p)^2 = -p I$ outside a finite set of primes. Choose a $\Pi$-stable $\Z_{23}$-lattice and consider the finite quotient $Q$ of $\Pi$ cut out jointly by the reduction $\bar\rho \colon \Pi \to \GL_n(\F_{23})$ and the mod-$23$ cyclotomic character $\chi_{23} \colon \Pi \to \F_{23}^\times$. By the Chebotarev density theorem~\cite{Neu99}, infinitely many primes $p$ split completely in the finite Galois extension corresponding to $Q$. For any such prime $p$ outside the excluded finite set, we have $\bar\rho(F_p) = I$ and $p \equiv 1 \pmod{23}$, so $\rho(F_p)^2 = -p I$ reduces modulo~$23$ to $I \equiv -I \pmod{23}$, a contradiction since $2 \in \F_{23}^\times$. In rank two, $\tr(\bar\rho(F_p)) = 0$ similarly yields $2 \equiv 0 \pmod{23}$ at every completely split prime; replacing $\rho$ by $\rho \otimes \eta$ immediately yields the twisted case.
\end{proof}

\section{Pointwise B\'ezout, Enough Points, and Non-Detectable Extensions}
\label{sec:bezout}

\secguide{This section states pointwise B\'ezout with its exact hypotheses (H1--H3), proves that $\cG^{\Z}$ has enough points by coherence, and constructs two counterexamples showing why stronger pointwise dichotomies fail.}

\subsection{Pointwise B\'ezout with exact hypotheses}
\label{subsec:bezout-thm}

Over $B = \cG^{\Z}$ with~(V$'$), let $j \colon U \hookrightarrow B$ denote the separated open and $Z$ its closed complement. Distinguish three hypotheses:
\begin{itemize}
\item[\textbf{(H1)}] The active prime of a leg is read from the residue characteristic of the local ring factor carrying its proper mark ideal.
\item[\textbf{(H2)}] One works with a conservative family of points (for testing vanishing of sheaves or quasi-isomorphisms of ordinary complexes via cohomology stalks).
\item[\textbf{(H3)}] Coefficients are finite locally constant / lisse (on a product of two finite-field \'etale topoi, finite lisse sheaves are $\Zhat^2$-representations).
\end{itemize}

\begin{theorem}[Pointwise B\'ezout]
\label{thm:pointwise-bezout}
Suppose every point ring of a topos $\cB$ is either a local ring or a product of two local rings (as for $B = \cG^{\Z}$~\cite{Duc26-06244}).
\begin{enumerate}
\item Under~\textup{(H1)}, two distinct active primes cannot coexist in a single local factor (and $a p^n + b q^m = 1$ kills any common quotient on which both $p^n$ and $q^m$ vanish). On a separated point, distinct active primes must occupy different factors. Under~\textup{(H2)}, if every separated stalk of a complex $K$ vanishes, then $j^* K = 0$; requiring distinct primes in one local factor yields zero everywhere.
\item On separated points, diagrams of finite projectives, kernels, lines, and isomorphisms defined componentwise with fixed local ranks and no shared data split canonically as products of one-leg diagrams; external operations on external complexes with K\"unneth factor; and any complex extended by zero from $Z$ satisfies $j^* K = 0$.
\item For $\cB = \cG^{\Z}$ with~\textup{(V$'$)}, every object of $\FLC(B)$ or $\FLC(U)$ lies in $\Fin(\Pi^2)$ under the standing two-leg equivalence~\eqref{eq:standing-flc}~\cite{Duc26-twoleg} (together with finite-cover extension~\cite{Duc26-06244}; this does not follow from~\textup{(H1)--(H3)} alone, nor does it force simple external tensor decompositions).
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), a common maximal ideal containing distinct primes $p, q$ contains~$1$; similarly $ap^n + bq^m = 1$ kills any common truncated algebra. Since inverse image at a point is exact, conservativity~(H2) gives $j^* K = 0$ whenever all separated cohomology stalks vanish. In~(2), the orthogonal idempotents of $A = A_1 \times A_2$ split finite projectives, lines, kernels, and morphisms functorially; shared data (such as a common global lattice or comparison isomorphism) are outside this hypothesis. Statement~(3) is the standing equivalence~\eqref{eq:standing-flc} from~\cite{Duc26-twoleg}.
\end{proof}

\subsection{Coherence and two counterexamples to stronger dichotomies}
\label{subsec:bezout-counterexamples}

In the full tower signature of $\cG^{\Z}$ (with~(V$'$) and optional torsion-free Horn sequents), ideal membership, regularity, locality, henselianness, domainhood, and the two-sided tail recursion at each index $n \in \Z$ are expressed by finite conjunctions, finite disjunctions, and existential quantifiers over finitely many variables. The theory is therefore small coherent, so Deligne's theorem~\cite[Exp.~VI, \S 9]{SGA4} guarantees that both $B$ and $U$ have enough points (the set models). Conservativity, however, does \emph{not} imply either that (H1)--(H3) alone force the product representation category or that ordinary stalks detect derived extensions:

\begin{counterexample}[Index-two slice and nonsplit stalk-invisible extension]
\label{cex:bezout}
\leavevmode
\begin{enumerate}
\item \emph{Index-two slice failing product extension:} On the separated $(2,3)$ arithmetic piece, pass to the finite \'etale slice corresponding to the index-two open subgroup
\[
  H = \{ (a, b) \in \Zhat^2 : a \equiv b \pmod 2 \}.
\]
This slice satisfies~\textup{(H1)--(H3)} (two residue rings, enough points, lisse coefficients). Yet the $\F_{23}$-character $\chi(a, b) = (-1)^{(a-b)/2 \bmod 2}$ of $H$ cannot extend to a one-dimensional character of $\Zhat^2$, because $\chi(2, 0) = -1$ has no square root in $\F_{23}$ ($23 \equiv 3 \pmod 4$). (Because this slice explicitly imposes an external parity comparison between the two legs, it is a counterexample to inferring product categories from~\textup{(H1)--(H3)} alone, not an~\textbf{S8} construction.)
\item \emph{Globally nonsplit extension invisible on ordinary stalks:} On $B = \cG^{\Z}$ itself, let $\tau_1, \tau_2 \colon \Pi^2 \to \Z_{23}^\times$ be the two leg cyclotomic characters ($\tau_i(F_r) = r$), define $\lambda(u) = \frac{1}{23}\log(u^{22}) \in \Z_{23}$ (convergent since $u^{22} \in 1 + 23\Z_{23}$; modulo~$23$, $\lambda(u) \equiv (u^{22} - 1)/23$), set $\alpha_i = \lambda(\tau_i)$, and form the continuous rank-two representation
\[
  \rho(g, h) = I + (\alpha_1(g) - \alpha_2(h)) N, \qquad N = \begin{pmatrix} 0 & 1 \\ 0 & 0 \end{pmatrix}.
\]
This defines a lisse extension of $\Lambda$ by $\Lambda$ on $B$ whose restriction to the collision locus $Z$ splits trivially (as $\tau_1 = \tau_2$ on $Z$). On the separated $(2,3)$ piece, we have $\alpha_1(F_2) \equiv 17$ and $\alpha_2(F_3) \equiv 17 \pmod{23}$, and $\alpha_1(F_2) \equiv 500$ and $\alpha_2(F_3) \equiv 385 \pmod{23^2}$, giving off-diagonal entry $\alpha_1(F_2) - \alpha_2(F_3) \equiv 115 \pmod{23^2}$. Hence $\rho$ is nonsplit on $U$ and globally, and cannot be an external tensor of two sheaves on the two factors (neither generator acts by a scalar on the rank-$2$ space). Yet at every ordinary point, forgetting monodromy pulls $\rho$ back to a split extension of vector spaces. Likewise, the cup class $\alpha_1 \smile \alpha_2 \in H^2(B, \F_{23})$ vanishes on $Z$ (by graded commutativity) and at every ordinary point, yet evaluates alternately on $(F_2, F_3)$ to $17^2 \equiv 13 \pmod{23}$.
\end{enumerate}
\end{counterexample}

\section{Elementary Nygaard Closings and Punctured Two-Mark Lattices}
\label{sec:nygaard-punctured}

\secguide{This section analyses two natural sources of non-constant geometric parameters: elementary Hodge--Tate modifications on $(\WCart_p^{\mathcal N})^2$ and punctured rank-two bundles on $U_{\mathrm{punc}} = D(a) \cup D(b)$ over the generic collided tower.}

\subsection{The shared Nygaard closing stack $\fC_p$ has Tate cohomology}
\label{subsec:nygaard}

Fix a prime $p \neq 23$, let $N = \WCart_p^{\mathcal N}$ and $P = \WCart_p$ over $\Spf\Z_p$, and let $t \colon L \to \cO$ be the universal Rees arrow on $N$, satisfying $j_{\HT}^* t = (\cI \hookrightarrow \cO)$ and $j_{\dR}^* t = (\cO \xrightarrow{1} \cO)$~\cite[Remarks~5.1.16, 5.3.11]{Bha22} (cf.~\cite{Duc26-06245}). Over a parameter scheme, fix two labelled parameter lines $D_1, D_2$ and the rank-two Rees gauge $E = D_1 L_1 \oplus D_2 L_2$ on $N^2$. On $P \times N$, enlarge $D_1 \cI_1 \oplus D_2 L_2$ to $D_1 \oplus D_2 L_2$ (an elementary modification along the Hodge--Tate ideal $\cI_1$) and identify the result with the de~Rham pullback by an automorphism of the remaining Rees bundle; perform the symmetric operation on $N \times P$, and impose commutation of the two composites on $P^2$.

In parameter frames, weight constraints on $[\A^1/\G_m]$ force the two modified comparisons to be triangular:
\[
  \Phi_1 = \begin{pmatrix} a & c\, t_2 \\ 0 & b \end{pmatrix} \begin{pmatrix} t_1 & 0 \\ 0 & 1 \end{pmatrix}, \qquad
  \Phi_2 = \begin{pmatrix} e & 0 \\ f\, t_1 & g \end{pmatrix} \begin{pmatrix} 1 & 0 \\ 0 & t_2 \end{pmatrix},
\]
with $a, b, e, g \in \G_m$ and $c, f \in \A^1$. Testing universally on independent framed Cartier--Witt charts $(z_i, 1, 0, \dots)$ cancels $\diag(t_1, t_2)$, showing that commutation on $P^2$ is equivalent to $AB = BA$ for $A = \bigl(\begin{smallmatrix}a&c\\0&b\end{smallmatrix}\bigr)$ and $B = \bigl(\begin{smallmatrix}e&0\\f&g\end{smallmatrix}\bigr)$. The resulting shared closing stack is
\begin{equation}
\label{eq:nygaard-stack}
\begin{aligned}
  \fC_p &= [Z / T], \qquad T = \G_m^2, \\
  Z &= \{ (a,b,e,g,c,f) \in \G_m^4 \times \A^2 : cf = 0,\; c(g-e) = 0,\; f(a-b) = 0 \}.
\end{aligned}
\end{equation}

\begin{theorem}[Nygaard closing stack: non-rational points, Tate cohomology, and mixed $(2,3)$ failure]
\label{thm:nygaard-tate}
\leavevmode
\begin{enumerate}
\item The special fibre of~\eqref{eq:nygaard-stack} is a union of three $4$-dimensional rational components ($c = f = 0$, $f = g - e = 0$, and $c = a - b = 0$), has reduced stack dimension~$2$, and contains non-rational geometric points ($a \in \overline{\F}_p^\times \setminus \F_p^\times$, invariant under $T$-conjugation).
\item Nevertheless, on the geometric special fibre with $\Lambda = \Z_{23}$, scaling $(c, f) \mapsto (sc, sf)$ ($s \in \A^1$) defines a $T$-equivariant $\A^1$-retraction onto $\G_m^4 \times BT$, yielding pure Tate cohomology
\[
  H^*(\fC_{p,\overline{\F}_p}, \Lambda)
  = \bigwedge\nolimits_\Lambda(\eta_a, \eta_b, \eta_e, \eta_g) \otimes_\Lambda \Lambda[u_1, u_2],
\]
with Poincar\'e series $(1 + z)^4 / (1 - z^2)^2$ and every generator $\eta_\bullet$ (degree~$1$) and $u_i$ (degree~$2$) of Tate type $\Lambda(-1)$.
\item At mixed primes $(2, 3)$, B\'ezout ($1 = 0$) rules out any nonzero common truncated structural algebra receiving both finite stages; thus no intrinsic $(2,3)$ gauge or excursion exists on~\eqref{eq:nygaard-stack}. The componentwise product replacement $[\GL_2/T] \times [\GL_2/T]$ has rational cohomology series $(1+z)(1+z^3)/(1-z^2)^2$ per factor, pure Tate Frobenius action (by torus localization to the diagonal), and yields only the product control $5/3$ with rank-$2$ translates.
\end{enumerate}
\end{theorem}

\begin{proof}
The three components of $Z$ follow from testing the two opens $c \neq 0$, $f \neq 0$ and their complement $c = f = 0$; $T$-conjugation fixes $(a,b,e,g)$, so $a \notin \F_p^\times$ cannot descend to $\F_p$. For~(2), the scaling homotopy preserves $cf = c(g-e) = f(a-b) = 0$ and commutes with $T$; $\A^1$-homotopy invariance applies levelwise on the simplicial nerve $[Z/T]_\bullet$, reducing $H^*(\fC_{p,\overline{\F}_p}, \Lambda)$ to $H^*(\G_m^4 \times BT, \Lambda)$ with Kummer generators $\eta_\bullet \in H^1(\G_m, \Lambda) = \Lambda(-1)$ and Chern classes $u_i \in H^2(B\G_m, \Lambda) = \Lambda(-1)$. Statement~(3) follows from Theorem~\ref{thm:pointwise-bezout}(1); for $[\GL_2/T]$, the $\GL_2$-fibration over $BT$ has trivial differential on the degree-$3$ exterior generator (by the identity section), and localization on the strata where an off-diagonal entry trivializes $\pm(u_1 - u_2)$ injects $H^*([\GL_2/T], \Q_{23})$ into the split Tate cohomology of the diagonal torus.
\end{proof}

\subsection{Punctured two-mark lattices: \v{C}ech class $c/(ab)$ and localized rigidity}
\label{subsec:punctured}

Using the tower presentation of Section~\ref{subsec:preliminaries}, let $C = (R_{\Z})_Q^{\sh}$ be the generic collided strict henselization of $\cG^{\Z}$, with distinct prime marks $a = \iota_{1,0}$ and $b = \iota_{2,0}$, simultaneous localization $R = C[1/(ab)]$, and punctured spectrum $U_{\mathrm{punc}} = D(a) \cup D(b) \subset \Spec C$.

\begin{theorem}[Punctured two-mark bundles, vanishing on separation, and localized rigidity]
\label{thm:punctured-lattices}
\leavevmode
\begin{enumerate}
\item \emph{Freeness on the intersection:} Every rank-two finite projective $R$-module is free, so $\Vect_2(R) \simeq B\GL_2(R)$.
\item \emph{Nonconstant family on $U_{\mathrm{punc}}$ vanishing on separation:} Choosing two further independent mark variables $s, t$ and setting $c = s + \lambda t$ ($\lambda \in \Q$), the syzygy bundles $\cE_c = \widetilde{K}_c|_{U_{\mathrm{punc}}}$ ($K_c = \ker(C^3 \xrightarrow{(a,b,c)} C)$) have clutching matrix
\[
  G_c = \begin{pmatrix} -b/a & -c/a \\ 0 & 1 \end{pmatrix} \in \GL_2(R),
\]
pairwise distinct Fitting ideals $\Fitt_2(K_c) = (a, b, c)$, and nonzero \v{C}ech extension class
\[
  [c/(ab)] \in H^1(U_{\mathrm{punc}}, \cO_{U_{\mathrm{punc}}}) = R / \bigl(C[1/a] + C[1/b]\bigr)
\]
with annihilator $(a, b)$. However, any constant-coefficient \'etale class pulls back to the split class along the $\A^1$-degeneration $c \mapsto v(s + u t)$ ($v \to 0$), and along the transverse separation arrow $C \to N_1 \times N_2$ the marks $a, b$ become comaximal, $U_{\mathrm{punc}}$ becomes affine, $[c/(ab)]$ vanishes identically, and every $\cE_c$ becomes free.
\item \emph{Localized ring rigidity:} On the full tower topos $B = \cG^{\Z}$ with~\textup{(V$'$)}, the localized ring object $\cA[1/(I_1 I_2)]$ admits only the identity natural unital ring endomorphism.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), by Section~\ref{subsec:preliminaries} (\cite[Example~2.14]{Duc26-06244}), $C$ is the filtered colimit of pointed strict localizations of regular polynomial stages containing $\Q$, in which $a, b$ remain independent regular parameters. Any rank-two projective $R$-module descends to a finite stage together with its rank-$2$ witnesses, where Keshari--Lokhande's theorem (building on Popescu)~\cite[Theorem~1.3]{KL14} for two regular parameters proves freeness.

For~(2), $(a, b, c)$ is a regular sequence in $C$, so $C[1/a] \cap C[1/b] = C$ and $\Gamma(U_{\mathrm{punc}}, \cE_c) = K_c$. The Koszul resolution $0 \to C \xrightarrow{(c,-b,a)^{\mathrm{tr}}} C^3 \to K_c \to 0$ yields $\Fitt_2(K_c) = (a,b,c)$, which distinguishes distinct $\lambda$ because $t \notin (a, b, s + \lambda t)$. Projecting to the third coordinate exhibits $\cE_c$ as an extension of $\cO_{U_{\mathrm{punc}}}$ by $\cO_{U_{\mathrm{punc}}}$ whose two patch lifts of $1$ differ by $c/(ab)$ up to sign. On $N_1 \times N_2$, $(a, b) = (1)$ implies $U_{\mathrm{punc}} = \Spec(N_1 \times N_2)$ is affine and $H^1(U_{\mathrm{punc}}, \cO_{U_{\mathrm{punc}}}) = 0$.

For~(3), let $D$ be a collided universal test ring (or separated product of two; Section~\ref{subsec:preliminaries} and~\cite[\S 3]{Duc26-twoleg}), $w = ab$, and adjoin a strict local variable $y$ at zero to form $B_y \hookrightarrow D[[y]]$ (injective by Krull intersection at Noetherian polynomial stages and colimit exactness), hence $B_y[1/w] \hookrightarrow D[1/w][[y]]$. Any natural unital endomorphism $\psi$ of $\cA[1/(I_1 I_2)]$ sends $y$ to a power series $f(y)$ satisfying $f(0) = 0$, $f(y+z) = f(y) + f(z)$, and $f(yz) = f(y) f(z)$ in each characteristic-zero domain factor, forcing $f(y) \in \{0, y\}$. Evaluating $y \mapsto w$ via the local map rules out $f = 0$ because $\psi(w)$ must remain invertible. Hence $\psi(y) = y$, so $\psi$ fixes $w$ and $wd$ for all $d \in D$, hence fixes $D[1/w]$. Enough points and universality of the test rings (every element of an arbitrary model is the image of an extra variable from a universal test ring~\cite{Duc26-twoleg}) conclude $\psi = \id$.
\end{proof}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,198)(0,0)
  \put(0,0){\includegraphics{figures/fig2_mechanisms_quad.pdf}}
  \put(105,183){\makebox(0,0){\scriptsize\bfseries 1. Adelic Stabilizers (\S\ref{sec:adelic})}}
  \put(105,160){\makebox(0,0){\tiny $u=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr),\; v=\bigl(\begin{smallmatrix}1&0\\23&1\end{smallmatrix}\bigr)$: generic yes, closed $r$ no}}
  \put(105,142){\makebox(0,0){\tiny $\implies$ non-open subterminal of $S_{\et}$ (no all-prime $\cU$)}}
  \put(105,122){\makebox(0,0){\tiny $g=\bigl(\begin{smallmatrix}1&0\\23p&1\end{smallmatrix}\bigr)\in K(p)\setminus\Gamma_0(p^2)$ blocks fusion}}
  \put(315,183){\makebox(0,0){\scriptsize\bfseries 2. Excursions \& Chebotarev (\S\ref{sec:tate-excursions})}}
  \put(315,160){\makebox(0,0){\tiny Residue: $S(F^a,F^b)=1+p^{a-b}\;\mapsto\;(3,\tfrac{3}{2},5)$}}
  \put(315,142){\makebox(0,0){\tiny Generic: $S(g,h)=1+\tau(g)\tau(h)^{-1}\;\mapsto\;S(F_2,F_3)=\tfrac{5}{3}$}}
  \put(315,122){\makebox(0,0){\tiny Drinfeld $F_p^2=-p$ $\xrightarrow{\text{Chebotarev}}$ $I\equiv -I\pmod{23}$}}
  \put(105,85){\makebox(0,0){\scriptsize\bfseries 3. Separation Loss (\S\S\ref{sec:bezout}--\ref{sec:nygaard-punctured})}}
  \put(105,63){\makebox(0,0){\tiny Collided $C=(R_{\Z})_Q^{\sh}$ \qquad\quad Separated $N_1\times N_2$}}
  \put(42,36){\makebox(0,0){\tiny $[c/(ab)]\neq 0$}}
  \put(105,45){\makebox(0,0){\tiny $(a,b)=(1)$}}
  \put(168,36){\makebox(0,0){\tiny $H^1(U_{\mathrm{punc}},\cO)=0$}}
  \put(105,18){\makebox(0,0){\tiny Mixed Nygaard $(2,3)$: $1=0$; $\End(\cA[1/(I_1I_2)])=\{\id\}$}}
  \put(315,85){\makebox(0,0){\scriptsize\bfseries 4. Regular-Torsor Orbit Screen (\S\ref{sec:horizontal})}}
  \put(266,52){\makebox(0,0){\tiny\bfseries Horizontal $\PP^1_A$}}
  \put(266,38){\makebox(0,0){\tiny $e_+^* \simeq e_-^* \implies \Delta\Pi$}}
  \put(266,24){\makebox(0,0){\tiny $|H|=6$ orbits in $S_3^2$}}
  \put(364,52){\makebox(0,0){\tiny\bfseries Necessary on $U$ (Thm.~\ref{thm:common-target})}}
  \put(364,38){\makebox(0,0){\tiny independent $g_1^*, g_2^*$}}
  \put(364,24){\makebox(0,0){\tiny $1$ transitive orbit in $H_1\times H_2$}}
\end{picture}
\caption{Four concrete obstruction mechanisms audited across Sections~\ref{sec:adelic}--\ref{sec:horizontal}, together with the necessary regular-torsor orbit screen on separated components (met by $\cG^{\Z}$ and Section~\ref{subsec:rel-curve}, failed by structural horizontal graphs on $\PP^1_{W_M(R)}$).}
\label{fig:mechanisms-quad}
\end{figure}

\section{The Connected Two-Prime Witt Parameter and Absolute Flatness}
\label{sec:witt-param}

\secguide{This section constructs a connected ring $A_0 = W_M(\Z_{(2,3)})$ carrying both primes $2$ and $3$ simultaneously, proves that no point model of $\cG^{\Z}$ reaches it, and establishes both absolute flatness at characteristic-zero ghosts and the Tate collapse of its geometric parameter cohomology.}

\subsection{The connected Witt parameter and reachability}
\label{subsec:witt-connected}

Let $M = \{2^i 3^j : i, j \ge 0\}$ be the divisor-stable truncation set for the primes $2$ and $3$, and write $W_M(R)$ for the big Witt ring truncated to $M$, with commuting Witt Frobenii $F_2, F_3$ and composite $F = F_2 F_3$~\cite{Bor11}. (For divided-ghost studies of the quotient of the big Witt scheme by units, see~\cite[\S 2.4]{LeB26-03712}.) On tests where $6$ is regular in $A = W_M(R)$, set $D_r = V(r) \subset \Spec A$ ($r = 2, 3$) and define two closing groupoids:
\begin{itemize}
\item $\cC$: rank-two finite projectives $E$ on $A$ with an injection $B \colon F^* E \to E$ whose cokernel is a line on each $D_r$;
\item $\cC^\square$: rank-two finite projectives $E$ with commuting elementary injections $B_r \colon F_r^* E \to E$ ($B_2 F_2^* B_3 = B_3 F_3^* B_2$, $r = 2, 3$).
\end{itemize}
Write $T_r$ for pullback of the diagram by $F_r$. When $3 \in R^\times$, the map $x \mapsto (\res_{2^\bullet} F_3^j x)_{j \ge 0}$ is a natural isomorphism $W_M(R) \xrightarrow{\sim} \prod_{j \ge 0} W_{2^\infty}(R)$ (where $W_{p^\infty}$ denotes the infinite $p$-typical Witt functor) on which $F_2$ acts componentwise and $F_3$ is the \emph{one-sided} shift dropping slot~$0$ (distinct from bilateral tower reindexing).

\begin{proposition}[Connected two-prime Witt parameter, frames, and non-reachability]
\label{prop:witt-connected}
Set $R_0 = \Z_{(2,3)} = \{ a/b \in \Q : \gcd(b, 6) = 1 \}$ and $A_0 = W_M(R_0)$.
\begin{enumerate}
\item The ghost image of $A_0$ in $\prod_{i,j \ge 0} R_0$ consists precisely of arrays $(z_{ij})$ satisfying
\begin{equation}
\label{eq:witt-congruences}
  z_{ij} \equiv z_{i-1,j} \pmod{2^i} \quad (i > 0), \qquad
  z_{ij} \equiv z_{i,j-1} \pmod{3^j} \quad (j > 0).
\end{equation}
In particular, $A_0$ is connected with both $2$ and $3$ regular nonunits, and every constant rank-two projective over $A_0$ is free.
\item Both $\cC(R_0)$ and $\cC^\square(R_0)$ are nonempty, and the scalar-extension functor from the integral groupoid $\cG(2,3)$ into $\cC(R_0)$ has proper essential image (e.g.\ $B_2 = \diag(5,2), B_3 = \diag(1,3)$ lies in $\cC^\square(R_0)$ outside the determinant-$6$ image; note that $\cG(2,3) \to \cC(R_0)$ is not injective on isomorphism classes, as the two eigenlines at~$23$ collapse and the target gains the automorphism~$5$). Moreover, the composite functor $\cC^\square(R_0) \to \cC(R_0)$ has proper essential image: the modulo-$p$ invariants $d_j^p = \rank(b_j b_{j+1})$ are constant in $j$ on $\cC^\square$, whereas $B = \bigl(\begin{smallmatrix}z&-1\\6&0\end{smallmatrix}\bigr)$ realizes every pair of binary sequences in $\cC(R_0)$.
\item \emph{Non-reachability from point models:} No collided or separated point model of $\cG^{\Z}$ (and no local leg quotient ring) admits a unital ring homomorphism into $R_0$ or $A_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
The congruences~\eqref{eq:witt-congruences} follow by Dwork's lemma~\cite[Lemma~1]{Hes-Witt} (cf.~\cite{Hes15}) since $u^p \equiv u \pmod p$ on $R_0$. Adjacent congruences force any idempotent array to be constant, so $A_0$ is connected. Freeness of constant rank-two projectives over $A_0$ follows by representing $E$ as an idempotent matrix and choosing compatible $R_0$-bases recursively in $i + j$ via CRT lifts in $\GL_2(R_0)$ modulo $2^i$ and $3^j$.

For~(2), if $B = \diag(5, 6)$ were twisted-conjugate ($h_{ij} B_{ij} h_{i+1,j+1}^{-1}$) to determinant~$6$, taking determinants would give $(\det h)_{i+1,j+1} = u (\det h)_{ij}$ ($u \in \{5, 1/5\}$). Horizontally, each shift multiplies by the $2$-adic unit $u$ while acquiring $2$-adic congruences modulo $2^i$, forcing $(\det h)_{ij}$ to be constant along rows; vertically, the same argument with $3$-adic congruences modulo $3^j$ forces $(\det h)_{ij}$ to be constant along columns, hence $\det h$ is constant and $u = 1$, a contradiction. For $B = \bigl(\begin{smallmatrix}z&-1\\6&0\end{smallmatrix}\bigr)$, choosing $z_{ij} \in \Z$ recursively via CRT yields arbitrary prescribed residues modulo $2$ and $3$ satisfying~\eqref{eq:witt-congruences}.

For~(3), in every local ring at least one of $2$ and $3$ is a unit (since $(2,3) = (1)$), so no unital map sends a local ring into a ring where both $2$ and $3$ are nonunits. Any unital map from a finite product of local rings into a connected nonzero ring factors through one factor by the image of the idempotents, giving the same contradiction.
\end{proof}

\subsection{Absolute flatness at characteristic-zero ghosts and shift collapse}
\label{subsec:witt-cohom}

\begin{theorem}[Absolute flatness and parameter cohomology collapse]
\label{thm:witt-flatness-cohom}
\leavevmode
\begin{enumerate}
\item \emph{Vanishing of characteristic-zero Cartier modifications:} For every characteristic-zero field $k$, $W_M(k) \cong \prod_{\N^2} k$ is absolutely flat. Consequently, every locally principal effective Cartier ideal of $W_M(k)$ is the unit ideal, so no moving choice of Cartier divisors that remains Cartier on characteristic-zero geometric parameters can support a nonempty modification there.
\item \emph{Geometric parameter cohomology (finite observations, $L = \Q_{23}$):}
\begin{align*}
  H^*(\cC_{\bar\eta}, L) &= L[c_{1,k}, c_{2,k} : k \in \Z], &
    T_2^* c_{m,k} &= c_{m,k+1},\; T_3^* c_{m,k} = c_{m,k-1}, \\
  H^*(\cC^\square_{\bar\eta}, L) &= L[c_1, c_2], &
    T_2^* &= T_3^* = \id, \\
  H^*(\cC_{\bar p}, L) &= L[c_1, c_2, x_0, x_1, \dots]/(x_j^2 - c_1 x_j + c_2), &
    T_p^* x_j &= p x_j,\; T_q^* x_j = p^{-1} x_{j+1}, \\
  & &
    T_p^* c_m &= p^m c_m,\; T_q^* c_m = p^{-m} c_m, \\
  H^*(\cC^\square_{\bar p}, L) &= L[x]/(x^2) \quad (|x| = 2), &
    T_p^* x &= p x,\; T_q^* x = x,
\end{align*}
where $p \in \{2,3\}$ is active and $q$ is the other prime. Every arithmetic Galois action is pure Tate ($F_r$ acts by $r^d$ in degree $2d$), no finite-dimensional shift-stable subspace of $H^*(\cC_{\bar\eta})$ escapes constants, and no degree-$2$ comparison intertwines $T_p$ generically and specially on $\cC^\square$ (eigenvalues $1$ vs.\ $p$).
\end{enumerate}
\end{theorem}

\begin{proof}
Over a characteristic-zero field $k$, the ghost map identifies $W_M(k) \xrightarrow{\sim} \prod_{\N^2} k$, every local ring of which is a field (a zero ghost coordinate yields a nonzero annihilating idempotent); thus every regular element is a unit, proving~(1).

For~(2), over $\bar\eta$ both divisors vanish: in $\cC$, each diagonal ray $k = i - j \in \Z$ is a chain of isomorphisms, leaving classifying group $\prod_{\Z} \GL_2$ with inverse ray shifts $T_2, T_3$; in $\cC^\square$, path independence leaves one $\GL_2$ with $T_2 \simeq T_3 \simeq \id$. On a perfect characteristic-$p$ parameter, $W_M \cong \prod_{j \ge 0} W_{p^\infty}$ turns $\cC$ into infinite elementary chains $M_0 \supset M_1 \supset \cdots$ modulo $K = \GL_2(W_{p^\infty}(-))$, whose cohomology by the equivariant projective bundle formula is $L[c_1,c_2,x_0,x_1,\dots]/(x_j^2 - c_1 x_j + c_2)$, with $T_p^*$ scaling degree-$2m$ classes by $p^m$ and $T_q^*$ shifting $x_j \mapsto p^{-1} x_{j+1}$ and $c_m \mapsto p^{-m} c_m$. For $\cC^\square_{\bar p}$, the inactive isomorphism reduces to a single elementary $B \colon \sigma^* E \to E$, i.e.\ the twisted quotient $[K / H]$ where $H = \{ (a, b) \in K^2 : a D = D b \}$, $D = \diag(p, 1)$. Affine congruence fibres reduce $H^*(BH) = L[x, y]$ and the $K$-fibration over $BH$ to finite-type algebraic groups, where the degree-$1$ and degree-$3$ transgressions kill the regular sequence $(1-p)(x+y)$ and $(1-p^2)xy$, leaving $L[x]/(x^2)$ with $T_p^* x = p x$ and $T_q^* x = x$.
\end{proof}

\section{Horizontal Witt Graphs, the Tail Lemma, and the Common-Target Obstruction}
\label{sec:horizontal}

\secguide{To escape absolute flatness on characteristic-zero ghosts, we place horizontal graph divisors on $\PP^1_{W_M(R)}$. This section records the positive horizontal family, then proves the three obstructions for structural legs on this base: coincidence of the two leg pullbacks on finite covers, the non-Noetherian horizontal tail lemma, and the common-target / regular-torsor transitivity criterion.}

\subsection{Horizontal Witt graphs and the single-neighbour obstruction}
\label{subsec:horiz-graphs}

Inside $\Q[s, t]$, form the connected domain
\[
  R = R_0[s/3^n, t/2^n : n \ge 0] \qquad (R_0 = \Z_{(2,3)}),
\]
which satisfies $R/2 = \F_2[s]$ and $R/3 = \F_3[t]$, and put $A = W_M(R)$, $X = \Spec A$, and $P = \PP^1_X$ with affine coordinate $T$. Using the Frobenius lifts $\psi_2(s) = s^2$, $\psi_2(t) = t$ and $\psi_3(s) = s$, $\psi_3(t) = t^3$ on $R$, Dwork's lemma~\cite[Lemma~1]{Hes-Witt} characterizes the ghost image of $A = W_M(R)$ in $\prod_{v = (i,j) \in \N^2} R$ by the $\psi$-twisted congruences
\begin{equation}
\label{eq:witt-twisted-dwork}
  x_v \equiv \psi_p(x_{v - e_p}) \pmod{p^a R}
  \qquad (p \in \{2, 3\},\; v_p = a > 0),
\end{equation}
where $e_2 = (1,0)$ and $e_3 = (0,1)$. Defining $z_2, z_3 \in A$ by the integral ghost arrays ($C_{r,i} = \sum_{a=1}^i r^a$)
\begin{equation}
\label{eq:horiz-ghosts}
  w_{2^i 3^j}(z_2) = s^{2^i} + C_{2,i}, \qquad
  w_{2^i 3^j}(z_3) = t^{3^j} + C_{3,j},
\end{equation}
which satisfy~\eqref{eq:witt-twisted-dwork}, yields horizontal graph Cartier divisors $\Gamma_+ = V(T - z_2)$ and $\Gamma_- = V(T - z_3)$ on $P$ that stay Cartier at every characteristic-zero ghost, intersect at the first ghost $s = t$, and recover their active prime from the full section via $F_3 z_2 = z_2$ (with $F_2$ moving $z_2$ non-eventually-constantly) and $F_2 z_3 = z_3$ (with $F_3$ moving $z_3$).

\begin{proposition}[Horizontal closing, degree bound, and no single equivariant adelic neighbour]
\label{prop:horiz-closing}
\leavevmode
\begin{enumerate}
\item The degree-preserving chain $E \subset E^+ \supset E' \simeq F^* E$ (enlarging along $\Gamma_+$ and decreasing along $\Gamma_-$) exists globally over $A$ (e.g.\ $E = \cO^2$ via $(T - z_2)/(T - z_3)$), reduces over any characteristic-zero field $k$ to independent Hecke chains on rays $i - j = \text{const}$ subject to a uniform bound on splitting degrees across all vertices, and has pure Tate finite-observation flag cohomology $L[c_1,c_2,x_1,\dots,x_{2n}]/(x_a^2 - c_1 x_a + c_2)$. Separate degree-changing closings ($E^+ \simeq F_2^* E$ or $E' \simeq F_3^* E$) are empty because fibre degree is locally constant and bounded.
\item No $\Gamma_0(23)$-equivariant rule can assign to every horizontal closing on the standard lattice a single rational elementary adelic neighbour at the recovered prime $r \in \{2, 3\}$.
\end{enumerate}
\end{proposition}

\begin{remark}[Generic-only movement of $F_q$-fixed positions]
\label{rem:horiz-movement-caveat}
There is a structural price for the invariance $F_q z_p = z_p$ used to detect the active prime $p$: by~\eqref{eq:witt-twisted-dwork}, any $F_q$-fixed section $z_p \in W_M(R)$ satisfies $w_1(z_p) = w_q(z_p) \equiv \psi_q(w_1(z_p)) \pmod{qR}$, forcing its first ghost $w_1(z_p)$ to be constant modulo~$q$ (on the opposite special fibre $R/q$). Movement of $z_2$ and $z_3$ is therefore generic only, bearing directly on~\textbf{S2}.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:horiz-closing}]
Part~(1) follows on $\PP^1_{\prod k}$ by bounding global generation of $V(d)$ and $V^\vee(d)$ at a finitely generated subring, partitioning the vertices into finitely many splitting types, and verifying $\Gamma(P, V) \xrightarrow{\sim} \prod_{ij} \Gamma(P_{ij}, V_{ij})$ via a finite presentation by sums of twists; iterating a degree-changing self-identification contradicts boundedness of the locally constant fibre degree.

For~(2), take $\gamma = \bigl(\begin{smallmatrix}1&1\\115&116\end{smallmatrix}\bigr) \in \Gamma_0(23)$ ($\det\gamma = 1$, $\tr\gamma = 117$). Over an algebraically closed characteristic-zero field, $\gamma$ has two eigenlines; enlarging and decreasing along one fixed eigenline on every ghost produces a $\gamma$-fixed horizontal closing. Yet the characteristic polynomial of $\gamma$ is $X^2 + X + 1 \bmod 2$ and $X^2 + 1 \bmod 3$, neither of which has a root in $\F_2$ or $\F_3$, so $\gamma$ fixes no elementary rational neighbour at $2$ or $3$.
\end{proof}

\subsection{Coincidence of the horizontal-graph legs on finite covers}
\label{subsec:horiz-coincide}

Let $\pi \colon P = \PP^1_X \to X = \Spec A$, let $e_+, e_- \colon X \to P$ be the two sections $\Gamma_+, \Gamma_-$, and let $f \colon X \to S = \Spec\Z[1/23]$ be the structural morphism (valid since $23 \in A^\times$). The scalar leg coincidence below extends the two-ghost Witt patching screen of~\cite[Proposition~8.1]{Duc26-12535} to the full infinite grid $W_M(R)$ and its relative projective line $\PP^1_{W_M(R)}$.

\begin{theorem}[Horizontal-graph legs coincide with diagonal arithmetic image]
\label{thm:horiz-diagonal}
\leavevmode
\begin{enumerate}
\item For the structural leg maps $g_\pm = f \pi e_\pm \colon X \to S$, we have $g_+ = g_- = f$. Moreover, $\pi^* \colon \FEt(X) \to \FEt(P)$ is an equivalence, so the two section pullbacks $e_+^*, e_-^* \colon \FEt(P) \to \FEt(X)$ are canonically isomorphic and induce the exact diagonal arithmetic image $\Delta\Pi \subset \Pi^2$ (cf.~\cite[Proposition~8.1(3)]{Duc26-12535}). Both Witt shifts $F_2, F_3$ commute with $f$ and act trivially on this arithmetic quotient.
\item Let $G_0 = \pi_1^{\et}(\Spec R_0)$ with Frobenius maps $d_2, d_3 \colon \Zhat \to G_0$. The category $\FEt(X)$ is equivalent to grids of finite continuous $G_0$-sets $(V_{ij})_{i,j \ge 0}$ equipped with $d_2$-equivariant horizontal edge isomorphisms and $d_3$-equivariant vertical edge isomorphisms (with no square relation). Adding commuting descent isomorphisms $F_p^* V \simeq V$ yields finite continuous $G_0$-sets with two permutations $b_2, b_3$ satisfying only $[b_p, d_p(\Zhat)] = 1$ ($p = 2, 3$); scalar covers from $S$ carry trivial descent and still coincide on both graphs.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\pi e_\pm = \id_X$, we have $g_+ = g_- = f$. Because $\pi \colon \PP^1_X \to X$ is flat, proper, and of finite presentation with geometrically connected, reduced fibres, every finite \'etale cover $Y \to \PP^1_{\bar k}$ of a geometric fibre (in arbitrary characteristic) is unramified, hence has $\Omega_{Y/\PP^1_{\bar k}} = 0$, so $2g(Y) - 2 = \deg(Y/\PP^1_{\bar k}) \cdot (-2)$ forces $\deg = 1$ and $\pi_1^{\et}(\PP^1_{\bar k}) = 1$. By the homotopy exact sequence~\cite[Tag~0C0J]{Stacks}, $\pi^*$ is an equivalence on $\FEt$, with both $e_+^*$ and $e_-^*$ canonical inverses. Composing the first ghost with $s = t = 0$ gives $A \to R_0 \to \Q$; since $S$ is normal and integral, $G_{\Q} \twoheadrightarrow \Pi$, so $f_*$ surjects onto $\Pi$ and $(e_+, e_-)$ has exact image $\Delta\Pi$ (up to independent base-path conjugation).

For~(2), $\FEt(R_0) \xrightarrow{\sim} \FEt(R)$ because $R = \bigcup_n R_0[s/3^n, t/2^n]$ and every finite \'etale cover of $\A^1$ over a characteristic-zero function field is constant by Riemann--Hurwitz, extending over each normal stage by~\cite[Tag~0BQL]{Stacks}. By the $\psi$-twisted Dwork criterion~\eqref{eq:witt-twisted-dwork} and nilpotent invariance~\cite[Tag~04DY]{Stacks}, edge identifications descend uniquely to $R_0/p^a$ and thence to $d_p$-equivariant bijections. Effectivity follows by choosing free $R_0$-bases of the vertex algebras recursively in $i + j$ via CRT lifts modulo $2^i$ and $3^j$, assembling the multiplication and perfect trace tensors~\cite[Tag~0BVH]{Stacks} entrywise over $A$. Imposing commuting $F_p^* V \simeq V$ identifies all vertices with $(0,0)$ path-independently and makes horizontal and vertical edge maps constant permutations $b_2, b_3$ commuting with $d_2, d_3$.
\end{proof}

\subsection{The horizontal tail lemma}
\label{subsec:horiz-tail}

Even locally at a point on a graph section, horizontal translates cannot satisfy the bilateral tail recursion~(T) and regular-generator axioms~(P4)+(V$'$) of $\cG^{\Z}$, with no Noetherian hypothesis required:

\begin{lemma}[Horizontal tail lemma]
\label{lem:horizontal-tail}
Let $D$ be any commutative ring, let $\fp \subset D$ be a prime ideal, and let $B$ be the strict henselization of $D[T]$ at a point lying on a section $T = a_0$ over $\fp$ ($a_0 \in D$). Assume $B / (T - a_0)$ is a domain. Then there is no regular element $b \in B$ divisible for every $n \ge 1$ by a product
\[
  P_n = \prod_{j=1}^n (T - a_{-j}),
\]
where each $a_{-j}$ lies in the strict local base $(D_{\fp})^{\sh} \subset B$ and each factor $T - a_{-j}$ lies in the maximal ideal $\fm_B$ (repetitions allowed).
\end{lemma}

\begin{proof}
Set $C = (D_{\fp})^{\sh}$; by compatibility of strict henselization with quotients~\cite[Tag~0GIN]{Stacks}, $C \cong B / (T - a_0)$, so $C$ is a domain. Put $L_{\mathrm{loc}} = C[T]_{(\fm_C, T - a_0)}$. By the universal property of strict henselization with compatible residue embeddings, $B = L_{\mathrm{loc}}^{\sh}$, so $L_{\mathrm{loc}} \to B$ is faithfully flat and ind-\'etale.

Let $K = \Frac(L_{\mathrm{loc}})$. Then $B \otimes_{L_{\mathrm{loc}}} K$ is a filtered colimit of finite-presentation \'etale $K$-algebras, hence is nonzero and absolutely flat. Since $b \in B$ is regular, its image in $B \otimes_{L_{\mathrm{loc}}} K$ is regular and therefore a unit. Clearing denominators produces a nonzero polynomial $f \in C[T]$ lying in $b B$. If $P_n \mid b$ in $B$ for every $n \ge 1$, then $f \in P_n B \cap L_{\mathrm{loc}} = P_n L_{\mathrm{loc}}$ by faithful flatness. Now $C[T]/P_n$ is finite over the local ring $C$, and modulo $\fm_C$ its defining polynomial is $(T - \bar a_0)^n$ because every $T - a_{-j} \in \fm_B$; hence $C[T]/P_n$ is already local at $(\fm_C, T - a_0)$. Consequently $P_n L_{\mathrm{loc}} \cap C[T] = P_n C[T]$, so $P_n$ divides $f$ in $C[T]$ for every $n \ge 1$, contradicting $\deg_T(f) < \infty$.
\end{proof}

Applying Lemma~\ref{lem:horizontal-tail} with $D = A = W_M(R)$ excludes every strict local horizontal graph ring (including points beyond coordinate ghosts) from serving as a full-tower model of $\cG^{\Z}$ under~\textup{(V$'$)} whenever \emph{all} marks and tails are realized as horizontal translates $T - a_{-j}$ with $a_{-j}$ in the strict local base, because the tail recursion~(T) forces a regular generator of $K_{r,0}$ to be divisible by all $P_n$. The lemma does \emph{not} exclude keeping independent non-horizontal tail variables in the coefficient base (as in Section~\ref{subsec:rel-curve}).

\subsection{The common-target obstruction and the necessary transitivity screen}
\label{subsec:common-target}

Parts~(1) and~(3) below record the common-target diagonal obstruction and regular-torsor transitivity screen established in~\cite[Propositions~5.1, 9.2 and Example~5.3]{Duc26-12535}, applied here to $\PP^1_{W_M(R)}$ alongside the new connectedness counterexamples in part~(2).

\begin{theorem}[Common-target obstruction and necessary transitivity screen]
\label{thm:common-target}
Let $\cB$ be a topos (or fibred category) equipped with two arithmetic pullback functors $g_1^*, g_2^* \colon \Fin(\Pi) \to \FLC(\cB)$.
\begin{enumerate}
\item \emph{Common-target obstruction}~\cite[Proposition~5.1, Remark~5.2]{Duc26-12535}\emph{:} If $g_1^*$ and $g_2^*$ are naturally isomorphic, then on every connected component of $\cB$ the joint monodromy image in $\Pi^2$ is contained in a conjugate of the diagonal $\Delta\Pi$. This applies in particular whenever $g_1, g_2$ factor through a subterminal target (the terminality wall of \textbf{S8}; see~\cite[Remark~5.2]{Duc26-12535}) or are sections of a projection $\pi \colon P \to X$ inducing an equivalence on $\FEt$ (Theorem~\ref{thm:horiz-diagonal}).
\item \emph{Connectedness is not the obstruction:} Connectedness of $\cB$ alone does not force diagonal image: $B\Pi \times B\Pi$ and (under~\eqref{eq:standing-flc}~\cite{Duc26-twoleg}) $\cG^{\Z}$ with~\textup{(V$'$)} are connected with independent leg pullbacks, and even $X = \Spec W_M(R)$ admits non-geometric abstract surjections $\pi_1^{\et}(X) \twoheadrightarrow \Pi^2$ by killing vertex groups and mapping the countably many off-tree edge generators of Theorem~\ref{thm:horiz-diagonal}(2) onto a countable dense subset of $\Pi^2$.
\item \emph{Necessary transitivity screen on separated components}~\cite[Example~5.3, Proposition~9.2]{Duc26-12535}\emph{:} For $(g_1^*, g_2^*)$ to surject onto $\Pi^2$ on a connected component of $\cB$ meeting separation (such as $U$ or the full base $B$; never a component contained in collision, where the image is necessarily diagonal), it is necessary (and, for continuous surjectivity on finite quotients, equivalent) that for every pair of connected finite Galois covers $T_1, T_2 \to S$ with regular groups $H_1, H_2$, the product $g_1^*(T_1) \times g_2^*(T_2)$ of the two pulled-back regular torsors be \emph{connected (transitive)} on that component. For a common nontrivial quotient $H$ (e.g.\ $H = S_3$), the horizontal sections of Theorem~\ref{thm:horiz-diagonal} instead split $H \times H$ into $|H|$ orbits ($6$ orbits for $S_3$).
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), a natural isomorphism $g_1^* \simeq g_2^*$ identifies the two induced $\Pi$-actions on the fibre functor of every finite quotient compatibly with refinement, confining the joint image to a conjugate of $\Delta\Pi$~\cite[Proposition~5.1]{Duc26-12535}. In~(2), $\cG^{\Z}$ is connected under~\eqref{eq:standing-flc} because $\FLC(\cG^{\Z}) \simeq \Fin(\Pi^2)$ allows no nonconstant section of the constant two-element set; on $X$, the spanning-tree presentation of Theorem~\ref{thm:horiz-diagonal}(2) has countably many independent off-tree edge generators, and $\Pi^2$ is topologically countably generated because finite Galois extensions of $\Q$ unramified outside $23$ form a countable system. In~(3), surjectivity onto $H_1 \times H_2$ is equivalent to transitivity of the monodromy action on the regular torsor $H_1 \times H_2$, i.e.\ connectedness of $g_1^*(T_1) \times g_2^*(T_2)$; when $g_1^* \simeq g_2^*$ and $H_1 = H_2 = H$, the diagonal action decomposes $H \times H$ into $|H|$ right-coset orbits indexed by $h_1^{-1} h_2$~\cite[Example~5.3]{Duc26-12535}.
\end{proof}

\section{Relative Curves on Collision Models, Framed Slices, and Derived Factorization}
\label{sec:curves-links}

\secguide{To test whether adding curve geometry directly over the independent-leg base $\cG^{\Z}$ breaks the diagonal collapse of Section~\ref{sec:horizontal}, this section places $\PP^1_A$ and higher-genus curves over collision models, classifies finite covers of principal framed opens $V_f$, establishes smooth-proper axis rigidity, and proves derived factorization of the punctured-neighbourhood direct image $Rj_*$ together with explicit collision link computations.}

\subsection{A relative projective line on collision models and componentwise splitting}
\label{subsec:rel-curve}

Retain $B = \cG^{\Z}$ with~\textup{(V$'$)} and the standing equivalence~\eqref{eq:standing-flc}~\cite{Duc26-twoleg}. Fix index~$0$ on each leg ($I_i = I_{i,0}$, $D_i = A/I_i$), keeping all mark and tail variables $\iota_{i,n}, \kappa_{i,n}$ in the coefficient presentation of Section~\ref{subsec:preliminaries} rather than realizing them as horizontal translates (thereby avoiding Lemma~\ref{lem:horizontal-tail}). Over each model $A$, take $P_A = \PP^1_A$ with coordinate $T$, zero section $O = V(T)$, and internal frame object $L_{\mathrm{fr}} = \mu_{1,0} \times \mu_{2,0}$ parametrizing actual generators $(a, b)$ of $(I_1, I_2)$. On a frame $(a, b)$, form the monic horizontal Cartier divisors $\Gamma_1 = V(T - a)$ and $\Gamma_2 = V(T - b)$. Reading the legs through \emph{intersection with the zero section}
\begin{equation}
\label{eq:zero-section-legs}
  Z_i = O \times_{P_A} \Gamma_i = \Spec D_i \qquad (i = 1, 2)
\end{equation}
rather than structural projections to $S$ avoids the diagonal collapse of Theorem~\ref{thm:horiz-diagonal}:

\begin{proposition}[Relative $\PP^1_A$ over $\cG^{\Z}$: independent torsors, restriction to marks, and non-invariant creation]
\label{prop:rel-curve-p1}
\leavevmode
\begin{enumerate}
\item \emph{Collision detection and independent regular torsors:} On a separated model $A = N_1 \times N_2$, $a - b \in A^\times$; on a collided model, $a, b \in \fm_A$ so $\Gamma_1$ and $\Gamma_2$ meet at~$O$ in the closed fibre (with canonical triple intersection $\Spec A/(I_1 + I_2)$). For any pair of connected finite Galois covers $T_1, T_2 \to S$ with groups $H_1, H_2$, reading the regular torsors $\mathcal T_i(A) = \Hom_{\Z[1/23]}(R_{H_i}, D_i)$ via~\eqref{eq:zero-section-legs} makes $\mathcal T_1 \times \mathcal T_2$ \emph{connected (transitive)} over $B$, over $U$, over both frame slices $B/L_{\mathrm{fr}}$ and $U/L_{\mathrm{fr}}$, and over the ordered-flag slice. On collision, the simultaneous action is diagonal with $|H|$ orbits for a common group $H$ ($6$ orbits vs.\ $1$ orbit of size~$36$ on $t$ for $S_3$, and $4$ orbits of size~$9$ on the $(2,3)$ residue piece; for the nonsolvable mod-$23$ representation of $E_4\Delta$ of projective orders $12, 11$ at $2, 3$ and image $\GL_2(\F_{23})$ of order $267{,}168$, $1$ orbit on $t$ vs.\ $267{,}168$ on $\delta$).
\item \emph{Restriction of horizontal modifications to marks:} For ordered elementary decreases $0 \to E_r \to E_{r-1} \to i_{r*} Q_r \to 0$ ($r = 1, 2$, $E_0 = \cO_P^2$) along $\Gamma_1, \Gamma_2$, pullback along $O$ yields exact sequences $0 \to M_r \to M_{r-1} \to Q_r \otimes_A D_r \to 0$ ($M_r = O^* E_r$, with vanishing $\mathrm{Tor}_1$ by regularity of $a, b$), compatible with every model arrow (including transverse separation and prime deletion~\eqref{eq:prime-deletion}). The endomorphism ring of each line cokernel is canonically $D_i$, recovering the same independent torsors.
\item \emph{Non-invariant creation class:} On the ordered flag scheme $Y$, the tautological class $c_1(Q_2 \otimes Q_1^\vee) = y - x$ restricts on coincidence to the exceptional scalar-endpoint divisor (self-intersection~$-2$). Integrating out the inactive projective line on each separated factor sends it to $h_2 - h_1$ in the active middle degree, with independent contraction $S(g, h) = 1 + \tau(g)\tau(h)^{-1}$ ($S(F_2, F_3) = 5/3$, translate rank~$2$). Crucially, $h_2 - h_1$ is a diagonal creation vector in a transported fibre, \emph{not} a global invariant vector of the independent $\Pi^2$-action: after the dual twist, the middle degree splits as $1 \oplus \tau_1 \tau_2^{-1}$, whose global invariants have rank~$1$ and miss the second diagonal entry.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), regularity of $a, b$ eliminates higher $\mathrm{Tor}$ in~\eqref{eq:zero-section-legs}. Connectedness of the frame and ordered-flag slices follows by prescribing index-$0$ generators (and invertible $2 \times 2$ framing matrices over $R_{\Z}[X_{ij}, Y_{ij}, (\det X \det Y)^{-1}]$) in the tower zig-zags of~\cite{Duc26-twoleg}; the arithmetic piece $t \colon S_{\et} \times S_{\et} \to U$ lifts to each slice with independent $\Pi^2$-action on $\mathcal T_1 \times \mathcal T_2$, preventing any nontrivial complemented partition. On collision, reduction to the local quotient $D_{12} = A/(I_1 + I_2)$ identifies the two torsors and gives $|H|$ diagonal orbits. For $E_4 \Delta$ ($a_2 = 216, a_3 = -3348$), modulo~$23$ the arithmetic Frobenius polynomials at $2, 3$ have trace-determinant pairs $(9, 16)$ and $(10, 12)$, giving projective orders $12$ and $11$; Dickson's classification of subgroups of $\mathrm{PGL}_2(\F_{23})$ together with $\gcd(15, 22) = 1$ forces full image $\GL_2(\F_{23})$.

For~(2), in a basis adapted to the quotient line, $E_1$ has basis $(T-a)e_1, e_2$, which stays locally free even at incidence; vanishing of $\ker(a \colon Q_1 \to Q_1)$ and $\ker(b \colon Q_2 \to Q_2)$ gives exactness of the pullback to $O$. For~(3), the projective bundle formula gives $H^*(Y, \Lambda) = \Lambda[x, y]/(x^2, y^2)$ with $\int_Y (y - x)^2 = -2$; varying the frames adds only external Kummer generators of type $\Lambda(-1)$. On $U$, $(F_2, 1)$ acts by $2$ on $\tau_1$ and by $1$ on $\tau_2$, so the $\Pi^2$-invariants of $1 \oplus \tau_1\tau_2^{-1}$ have rank~$1$, excluding $h_2 - h_1$.
\end{proof}

Replacing $\PP^1_A$ by an arbitrary relative curve $C_A \to \Spec A$ does not escape the componentwise splitting on separated models:

\begin{theorem}[Componentwise obstruction for relative curves on separated models]
\label{thm:componentwise-curve}
Let $C_A \to \Spec A$ be any relative curve over models of $\cG^{\Z}$ equipped with horizontal Cartier data. Suppose a moduli diagram is formed from vector bundles, line quotients, elementary kernels, morphisms, and finite compositions or fibre products of such diagrams by ordinary base change, with conditions checked separately on open-and-closed components and no shared extra choice between components.
\begin{enumerate}
\item On any separated model $A = N_1 \times N_2$, the curve splits as $C_A = C_{N_1} \amalg C_{N_2}$, and the moduli diagram splits canonically as the product of its restrictions to the two factors.
\item On the separated arithmetic piece $t$, if each restriction is built solely from its own factor, external complexes and K\"unneth maps remain within the product construction. For ordered split flag towers with fixed source and only tautological Chern classes, every scalar contraction of the resulting active coefficient is a sum of products of one-leg Tate characters (translate rank at most~$2$).
\end{enumerate}
\end{theorem}

\begin{proof}
The two central idempotents of $A = N_1 \times N_2$ decompose $C_A = C_{N_1} \amalg C_{N_2}$ by pullback, and restriction and disjoint union are inverse equivalences on vector bundles, line quotients, kernels, morphisms, and fibre products. On $t$, both factors pull back from their respective projections, so external complexes carry tensor-product actions. For successive projective-line bundles, the projective bundle formula is functorial in universal quotient Chern classes, yielding one Tate twist per selected line class; expanding matrix coefficients in these generators gives the stated scalar form.
\end{proof}

\subsection{Smooth non-Tate families and finite covers of principal framed opens}
\label{subsec:frame-slices}

Theorem~\ref{thm:componentwise-curve}(2) explicitly requires restricting to tautological flag classes: smooth positive-genus curve families over framed collision models \emph{can} depend on both generators and carry weight-one non-Tate cohomology through collision, while principal framed opens $V_f \subset B/L_{\mathrm{fr}}$ acquire non-abelian geometric monodromy that fails to descend to $B$:

\begin{proposition}[Smooth non-Tate Fermat family and singular/nodal contrasts]
\label{prop:fermat-non-tate}
Over framed models $(A, a, b)$ of $B/L_{\mathrm{fr}}$, consider the projective plane family
\[
  \mathcal F_{a,b} \colon X^{23} + Y^{23} - Z^{23} + ab\, X^8 Y^8 Z^7 = 0 \;\subset\; \PP^2_A.
\]
\begin{enumerate}
\item The family $\mathcal F_{a,b}$ is flat, projective, and smooth over every framed model (since $ab \in \fm$ at every maximal ideal and $23 \in A^\times$), with connected geometric fibres of genus $231$ and a nonzero abstract Kodaira--Spencer class in the $m = ab$ deformation direction in characteristic zero. On either leg quotient $D_i = A/(I_i)$ it specializes to the constant Fermat curve, whose $H^1$ has Frobenius eigenvalues of absolute value $\sqrt{r}$ at every prime $r \neq 23$ and is therefore not mixed Tate.
\item Multiplying the defining equation by $Z$ produces a singular family whose closed fibres are the Fermat curve meeting a line transversally at $23$ points, yet whose Mayer--Vietoris sequence still surjects onto Fermat $H^1$ through generization. (By contrast, proper reduced split nodal curves with rational normalizations and individually rational nodes and branches have pure Tate cohomology via the dual-graph normalization sequence; and the Legendre family $y^2 = x(x-a)(x-b)$ has cuspidal collided fibres with $H^1 = 0$ and split nodal separated fibres in residue characteristic $\neq 2$, so the cusp-to-node stalk map in $H^1$ has zero source.)
\end{enumerate}
\end{proposition}

\begin{proof}
Flatness holds by monicity in $X$; because $ab$ vanishes at every maximal ideal of $A$ (both at collision and on each separated factor), the Jacobian ideal on every closed fibre reduces to $(23 X^{22}, 23 Y^{22}, -23 Z^{22})$, which has no projective zero since $23 \in A^\times$, so properness forces the nonsmooth locus to be empty. In characteristic zero at $m = 0$, adjunction identifies the dual of $H^1(\cO_C) \to H^1(\cO_C(1))^3$ with surjective coordinate multiplication from degree~$19$ to~$20$, so $X^8 Y^8 Z^7 \notin (X^{22}, Y^{22}, Z^{22})$ gives a nonzero Kodaira--Spencer class. Smooth proper base change identifies $H^1$ on each $D_i$ with the leg pullback of Fermat cohomology, whose eigenvalues have weight~$1$ by Weil's theorem for curves. For~(2), the normalization/Mayer--Vietoris sequence is compatible with generization because the curve, line, and $23$-point intersection $X^{23} + Y^{23} = 0$ are smooth and proper over each model.
\end{proof}

To determine what new finite covers appear when a polynomial condition is imposed on the two frames $(a, b)$, fix $f \in \Z[1/23][A_1, A_2]$ and let $V_f \subset B/L_{\mathrm{fr}}$ be the principal open asserting $f(a, b) \in A^\times$, with separated open $V_f^\circ = V_f \cap (U/L_{\mathrm{fr}})$. Set
\[
  f_1(T) = f(0, T), \quad f_2(T) = f(T, 0), \qquad
  X_i = \Spec\Z[1/23][T, 1/f_i(T)], \qquad X_i^\circ = X_i[1/T].
\]

\begin{theorem}[Finite covers of principal framed opens and non-descent to $B$]
\label{thm:frame-slice-flc}
Assume~\eqref{eq:standing-flc}~\cite{Duc26-twoleg}. If either axis polynomial $f_1$ or $f_2$ vanishes identically, both $V_f$ and $V_f^\circ$ are empty. Otherwise, up to base points, evaluation on the opposite frame coordinate ($T \mapsto b \bmod a$ in $D_1$, $T \mapsto a \bmod b$ in $D_2$) induces equivalences
\begin{equation}
\label{eq:frame-flc}
\begin{aligned}
  \FLC(V_f^\circ) &\;\simeq\; \Fin\bigl(\pi_1^{\et}(X_1^\circ) \times \pi_1^{\et}(X_2^\circ)\bigr), \\
  \FLC(V_f) &\;\simeq\; \Fin\bigl(\pi_1^{\et}(X_1) \times \pi_1^{\et}(X_2)\bigr).
\end{aligned}
\end{equation}
In particular:
\begin{enumerate}
\item For $f = 1$ (the full frame slice $B/L_{\mathrm{fr}}$), $\FLC(B/L_{\mathrm{fr}}) \simeq \Fin(\Pi^2)$, so framing alone adds no new finite locally constant objects.
\item For $f = a - b$ (giving $V_f = U/L_{\mathrm{fr}}$), each axis is $\G_{m,S}$ with $\pi_1^{\et}(\G_{m,S}) = \Z_{23}(1) \rtimes \Pi$.
\item For $f = (a - b)(1 - a - b)$, and even for the collision-preserving norm open
\[
  f(a, b) = F(a + b) = \Phi_{23}(-a - b)\,\Phi_{23}(1 - a - b) \qquad (F(0) = 23 \in \Z[1/23]^\times),
\]
which contains \emph{every} collided point of $B/L_{\mathrm{fr}}$, each axis carries the finite \'etale Kummer--wreath cover over $R' = \Z[1/23, \zeta_{23}]$ given by $y^{23} = T + \zeta_{23}$, $z_j^{23} = 1 - \zeta_{23}^j y$ ($j \in \Z/23$), with non-abelian geometric monodromy quotient $W = C_{23} \wr C_{23} = C_{23}^{23} \rtimes C_{23}$ of geometric degree $23^{24}$ (whose specialization at $T = 0$ retains the full arithmetic group $W$ over $\Q(\zeta_{23})$).
\item \emph{Non-descent to $B$:} On any $V_f$, restriction from $B$ or $B/L_{\mathrm{fr}}$ factors through the projection $\pi_1^{\et}(X_1) \times \pi_1^{\et}(X_2) \twoheadrightarrow \Pi^2$. Consequently, no finite local system with nontrivial geometric monodromy on $V_f$ (such as the $W$-covers above) descends to $B/L_{\mathrm{fr}}$ or $B$.
\end{enumerate}
\end{theorem}

\begin{proof}
On $V_f^\circ$, one adapts the separated universal family of~\cite{Duc26-twoleg} to the ambient rings $P_i = R^{(i)}[\lambda_i, T_i, T_i^{-1}, 1/f_i(T_i)]$ over $Y_i = \A^1_{X_i^\circ}$ with frames $(\iota_{1,0}, T_2)$ and $(T_1, \iota_{2,0})$; imposing $u_{i,0} = 1$ in the unit-ratio comparison, strict-henselization ultraproduct descent, and the rectangle/K\"unneth argument give full faithfulness and equivalence onto $\Fin(\pi_1^{\et}(Y_1) \times \pi_1^{\et}(Y_2))$, and $\pi_1^{\et}(Y_i) \simeq \pi_1^{\et}(X_i^\circ)$ because $\A^1$ has only constant finite covers over a characteristic-zero function field.

Across collision ($f(0,0) \neq 0$), inverting $f(\iota_{1,0}, \iota_{2,0})$ and fixing the index-$0$ ratios to~$1$ preserves the finite-window separation-link and ultraproduct extension proof of~\cite{Duc26-06244}, giving full faithfulness $\FLC(V_f) \hookrightarrow \FLC(V_f^\circ)$. At the transverse point $C = (R_{\Z})_Q^{\sh} \to N_1 \times N_2$, $T = b$ generates a nonzero prime in the normal domain $C/J'_1 C$ and is not an $e$-th power ($e > 1$) in $K_1 = \Frac(C/J'_1 C)$, so $G_{K_1}$ surjects onto the entire local tame inertia at $T = 0$ while acting trivially on the transported finite set; purity of the branch locus~\cite[Tag~0BMB]{Stacks} then forces trivial inertia along $T = 0$ on both axes, establishing~\eqref{eq:frame-flc}.

Part~(1) follows from $\pi_1^{\et}(\A^1_S) \simeq \Pi$, and~(2) follows from the geometric/arithmetic exact sequence~\cite[Tag~0BTU]{Stacks} since primes $\ell \neq 23$ yield inseparable power models $T = z^\ell$ on the $\ell$-fibre. For~(3), $\prod_j (1 - \zeta_{23}^j y) = 1 - (T + \zeta_{23})$ ensures all radicands are units on $X_i$; valuations at $y = \zeta_{23}^{-j}$ over $\overline{\Q}(y)$ show the $23$ Kummer classes are linearly independent modulo~$23$, giving geometric degree $23^{24}$ and wreath monodromy $W$. At $T = 0$, $y^{23} = \zeta_{23}$ and $(\prod_j z_j)^{23} = 1 - \zeta_{23}$ are independent over $\Q(\zeta_{23})$, so the arithmetic Galois image surjects onto $W \twoheadrightarrow C_{23}^2$ and generates all of $W$ via the cyclic module $\F_{23}[t]/(t - 1)^{23}$. Part~(4) is immediate from~(1) and functoriality of~\eqref{eq:frame-flc}.
\end{proof}

\subsection{Smooth-proper rigidity, derived factorization of $Rj_*$, and collision links}
\label{subsec:derived-factorization}

Passing from finite covers to lisse complexes and punctured-neighbourhood direct images yields two further obstructions that complete the picture on $\cG^{\Z}$: smooth-proper axis evaluations recover only the imported origin representation, and the separated open is a product of topoi whose derived pushforward $Rj_*$ factors canonically into one-slot pieces.

\begin{proposition}[Smooth-proper axis rigidity and Fermat irreducibility blocks]
\label{prop:smooth-proper-rigidity}
Assume~\eqref{eq:standing-flc}~\cite{Duc26-twoleg}, and suppose each leg supplies a finite-level lisse $\Lambda$-system $V_i$ by evaluating a smooth proper family of finite presentation on $D_i = A/I_{i,0}$ compatibly with model base change. Assume further that on the separated piece $t$, the construction of $V_i$ uses only factor~$i$ and reduces on the collided piece $\delta$ (or along the full polynomial axis $\A^1_S$, where every lisse sheaf descends to $S$) to a fixed smooth proper origin scheme $\mathcal C_0/S$ with cohomology $V$ and Galois representation $\rho_0 \colon \Pi \to \GL(V)$.
\begin{enumerate}
\item Then $V_i \simeq \mathrm{pr}_i^* V$ on all of $B$. On the labelled tensor $V_1 \otimes V_2^\vee$ (identifying the diagonal with $\End(V)$ via identity creation and trace annihilation), the two-leg excursion is strictly
\[
  S(g, h) = \tr\bigl(\rho_0(g)\,\rho_0(h)^{-1}\bigr) \qquad ((g, h) \in \Pi^2).
\]
(Note that lissity alone without the one-factor and origin hypotheses does \emph{not} force this: for a nontrivial character $\chi$ of $\Pi$, $\Lambda$ and $\chi \boxtimes \chi^{-1}$ have identical diagonal restrictions yet distinct excursions.)
\item For the Fermat deformation $\mathcal F_{a,b}$ of Proposition~\ref{prop:fermat-non-tate}, the perturbation $ab\, X^8 Y^8 Z^7$ vanishes identically on both $D_i$, so its $H^1$ descends canonically to the fixed Fermat origin cohomology. Over $\overline{\Q}_{23}$, this $462$-dimensional $\Pi$-representation decomposes into $21$ irreducible $22$-dimensional Jacobi-sum blocks (indexed by $t \in \F_{23} \setminus \{0, -1\}$), with no $2$-dimensional constituent.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), a representation of $\Pi^2$ factoring through projection~$i$ is uniquely determined by its diagonal restriction along $\delta$; smooth proper base change identifies the restriction over $\delta$ with $V$, giving $V_i \simeq \mathrm{pr}_i^* V$, and on $V_1 \otimes V_2^\vee$ the action of $(g, h)$ on $X \in \End(V)$ is $\rho_0(g) X \rho_0(h)^{-1}$, whose trace on $X = \id$ is $\tr(\rho_0(g)\rho_0(h)^{-1})$. (If the family is smooth proper over the whole axis $\A^1_S$, $\pi_1^{\et}(\A^1_S) \simeq \Pi$ directly descends its lisse cohomology to $S$ and identifies it at~$0$.)

For~(2), the $\mu_{23}^2$-eigenspaces on $H^1$ are the $462$ pairs $(a, b) \in \F_{23}^2$ with $a, b, a+b \neq 0$, partitioned into $21$ Galois orbits $\{(x, tx) : x \in \F_{23}^\times\}$ ($t \neq 0, -1$). At the prime $47 \equiv 1 \pmod{23}$, choosing $\chi(u) \equiv u^2$ on $\F_{47}^\times$ makes the Jacobi-sum eigenvalue for $(x, tx)$ nonzero modulo the chosen prime above~$47$ precisely on $H_t = \{1 \le x \le 22 : [x] + [tx] > 23\}$. Using $B_2 = \sum_{x=1}^{22} x^2/23 = 165$ and squaring $[kx] = kx - 23\lfloor kx/23\rfloor$ gives $\sum_{x \in H_t} x \equiv (B_2/2)(1 + t^{-1} - (t+1)^{-1}) \pmod{23}$, which is nonzero since $t^2 + t + 1$ has no root in $\F_{23}$. Hence $H_t$ has trivial multiplicative stabilizer in $\F_{23}^\times$, so Frobenius at~$47$ has simple spectrum within each $22$-element orbit; transitivity of the cyclotomic permutation makes each $22$-dimensional block irreducible over $\overline{\Q}_{23}$.
\end{proof}

Finally, let $V \subset B/L_{\mathrm{fr}}$ be the full base $B$, the full frame slice $B/L_{\mathrm{fr}}$, or a principal framed open $V_f$ (such as the norm open $F(a+b) \in A^\times$ of Theorem~\ref{thm:frame-slice-flc}(3)), with separated open $j \colon V^\circ \hookrightarrow V$ and closed collision complement $i \colon Z_V \hookrightarrow V$.

\begin{theorem}[Separated topos product, derived factorization of $Rj_*$, and collision links]
\label{thm:derived-factorization}
\leavevmode
\begin{enumerate}
\item \emph{Separated product of topoi:} As a topos over $\mathrm{Set}$, the separated open splits canonically as a product of two one-slot coherent topoi,
\[
  V^\circ \;\simeq\; E_1 \times E_2,
\]
where $E_k$ classifies a single strictly henselian local factor with active marks proper, opposite marks unit, and the slot-$k$ conditions (and similarly $U \simeq E_1^{\mathrm{unfr}} \times E_2^{\mathrm{unfr}}$ on the unframed base $B$).
\item \emph{Derived factorization of $Rj_*$:} For coefficients in a field or $\Z$ and bounded-below complexes $A_k$ on $E_k$, there are canonical one-factor complexes $K_k(A_k)$ on $V$ and a natural isomorphism
\begin{equation}
\label{eq:derived-factorization}
  Rj_*(A_1 \boxtimes^{\mathbf L} A_2) \;\simeq\; K_1(A_1) \otimes^{\mathbf L} K_2(A_2).
\end{equation}
Reducing to $\Lambda = \Z/23^m\Z$, for any finite free $\Lambda$-local systems $P_1, P_2$ on $V$ restricting to the respective slot sheaves,
\[
  Rj_* j^*(P_1 \otimes_\Lambda P_2)
  \;\simeq\; \bigl(P_1 \otimes_\Lambda^{\mathbf L} K_1(\Lambda)\bigr)
  \otimes_\Lambda^{\mathbf L} \bigl(P_2 \otimes_\Lambda^{\mathbf L} K_2(\Lambda)\bigr),
\]
with the adjunction unit given by the tensor of the two one-slot constant units.
\item \emph{Stalk and explicit collision links:} At any collided model $C$, the stalk of $K_k(\Lambda)$ is $D_k(C) = R\Gamma(E_k[C], \Lambda)$ (where $E_k[C]$ adjoins a homomorphism from the positive atomic diagram of $C$ to the slot-$k$ theory). At the universal transverse collision $C = (R_{\Z})_Q^{\sh}$, the chart $Y_k = \Spec\bigl((C/J'_k C)[1/\iota_{3-k,n} : n \in \Z]\bigr)$ yields $D_k(C) \simeq R\Gamma((Y_k)_{\et}, \Lambda)$ and the exterior Kummer algebra
\begin{equation}
\label{eq:transverse-link}
  H^q\bigl((Rj_* j^* P)_C\bigr)
  \;\cong\; P_C \otimes_\Lambda \bigwedge\nolimits^q_\Lambda
  \left(\bigoplus_{i \in \{1,2\},\, n \in \Z} \Lambda(-1)\, e_{i,n}\right)
  \qquad (P = P_1 \otimes_\Lambda P_2).
\end{equation}
By contrast, at the equal-mark collision $C_=$, the sites $E_k[C_=]$ are empty, so $(Rj_* j^* P)_{C_=} = 0$ identically.
\item \emph{Compact pushforward on the frame scheme:} For the norm open $k \colon \mathcal O = \{F(a'+b') \in A^\times\} \hookrightarrow \mathcal F$ inside the frame torsor $p \colon \mathcal F \to \Spec A$, the compact pushforward $Rp_! k_! \Lambda$ glues across frame changes by bihomogenized boundary compactification; on a separated factor it has fibre $\G_m \times (\G_m \setminus D)$ with $d_0 = 44$ distinct characteristic-zero punctures (compact ranks $1+d_0, 2+d_0, 1$ in degrees $2, 3, 4$, vs.\ $1, 2, 1$ at collision) and cyclotomic permutation specialization, while the supported sheaf $k_! \Lambda$ itself fails descent across $\mathcal F \times_A \mathcal F$ (varying stalk ranks $0$ and $1$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), on any separated model the henselian-pair axiom and Chinese remainder theorem supply a unique central idempotent equal to~$1$ modulo $I_{1,0}$ and~$0$ modulo $I_{2,0}$, splitting the ring, predicates, and conjunctive unit conditions functorially into the two slot theories $E_1, E_2$ (checked at the conservative set models of~\cite{Duc26-06244}).

For~(2), let $\mathcal P$ be the presheaf topos on the small finite-limit syntactic category of contexts of equations and predicate atoms, with geometric embedding $e \colon V \hookrightarrow \mathcal P$ ($e^*$ exact sheafification) and slot maps $u_k \colon E_k \to \mathcal P$; define $K_k(A_k) = e^* R u_{k*} A_k$. A representable context $x$ pulls back on the product ring to the rectangle $(x_1, x_2)$ ($x_k = u_k^* x$) of coherent slices. Since presheaf evaluation at $x$ is exact and the coefficient ring (field or $\Z$) has finite weak dimension, Lu--Zheng's K\"unneth theorem for coherent topoi~\cite[Corollary~1.22(b)]{LZ19} makes the exterior cup map
\[
  R\Gamma(E_1/x_1, A_1) \otimes^{\mathbf L} R\Gamma(E_2/x_2, A_2)
  \;\xrightarrow{\;\sim\;}\;
  R\Gamma\bigl((E_1/x_1) \times (E_2/x_2), A_1 \boxtimes^{\mathbf L} A_2\bigr)
\]
a natural isomorphism for all $x$. Hence $R(ej)_*(A_1 \boxtimes^{\mathbf L} A_2) \simeq R u_{1*} A_1 \otimes^{\mathbf L} R u_{2*} A_2$ in $\mathcal P$; applying $e^*$ (with $e^* R e_* \simeq \id$) gives~\eqref{eq:derived-factorization}. Applying $\otimes_{\Z}^{\mathbf L} \Lambda$ (using the two-term resolution $\Z \xrightarrow{23^m} \Z$) and the projection formula for dualizable $P_k$ gives the $\Lambda$-statement.

For~(3), the stalk $(K_k(\Lambda))_C$ is the filtered colimit of $R\Gamma(E_k/x_k, \Lambda)$ over tuples at $C$, which equals $R\Gamma(E_k[C], \Lambda)$ by coherence of the inverse limit of sites~\cite[Exp.~VI, 8.7.7]{SGA4}. At $C = (R_{\Z})_Q^{\sh}$, the quotient by all active marks defines $r \colon E_k[C] \to (Y_k)_{\et}$ and the ambient \'etale structure sheaf along $Y_k \hookrightarrow \Spec C[1/\iota_{3-k,\bullet}]$ defines $s \colon (Y_k)_{\et} \to E_k[C]$ with $rs \simeq \id$ and a natural model arrow $sr \Rightarrow \id$ (via unique henselian-pair lifts), forcing $r^*, s^*$ to be inverse on constant cohomology. Acyclicity of the strict local origin and relative purity for smooth coordinate hyperplanes~\cite[Exp.~XVI, \S 3]{SGA4} inductively add one exterior Kummer class $e_{3-k,n} \in H^1$ of twist $\Lambda(-1)$ per inverted opposite mark, giving~\eqref{eq:transverse-link} in the filtered colimit. At $C_=$, opposite marks are associates, so inverting one makes the active ideal the unit ideal and $E_k[C_=]$ is empty.

For~(4), writing $a' = au$, $b' = bv$ and compactifying by $\PP^1 \times \PP^1$ identifies $Rp_! k_! \Lambda = \mathrm{fib}(R\bar p_* \Lambda \to R(\bar p|_{\partial})_* \Lambda)$ invariantly under frame rescalings $(c, d)$. On $a = 0$, $F(bv) \neq 0$ leaves $\G_m \times (\G_m \setminus D)$; in characteristic zero the $22$ roots $-\zeta^j$ and $22$ roots $1 - \zeta^j$ ($j \not\equiv 0 \pmod{23}$) are disjoint (two roots of unity differing by~$1$ would be primitive $6$th roots), giving $d_0 = 44$. Specializing the finite union of puncture sections $[b : d]$ to $\infty$ at $b = 0$ induces the pullback map $[c_0, c_\infty] \mapsto [c_0, c_\infty, (c_\infty)_{d \in D}]$ on $H_c^1$.
\end{proof}

\section{The Refined Two-Leg Dilemma and the Remaining Gluing Datum}
\label{sec:dilemma}

\secguide{This final section synthesizes the obstructions of Sections~\ref{sec:adelic}--\ref{sec:curves-links} into a master verdict table against Wall~B, states the refined two-leg dilemma precisely (separating the necessary transitivity screen from the one-slot ceiling on $\cG^{\Z}$), and connects the remaining gluing datum to the residual geometric K\"unneth problem of~\cite{Duc26-12535}.}

\begin{table}[t]
\centering
\caption{Summary of the obstructions proved in this paper and their Wall~B status.}
\label{tab:master-map}
\footnotesize
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}p{2.35cm}p{4.35cm}p{4.65cm}p{1.65cm}@{}}
\toprule
\textbf{Section / Construction} & \textbf{Proved Positive Behaviour} & \textbf{Exact Obstruction / Limit} & \textbf{Wall~B Hit} \\
\midrule
\S\ref{subsec:frozen-adelic}: Frozen adelic $\sS_{p,q}$ & Positive returns $\simeq \cG(p,q)$; parabolic traces $-5, 6, -10$ & Primes frozen; no functorial prime label; nonsplit torus blocks open retraction & S2, S3, S8 \\
\S\ref{subsec:unfrozen-obstructions}: Unfrozen $\cU_\Sigma \to \sL$ & Repairs~\eqref{eq:prime-deletion} at finite $\Sigma$; middle-lattice span gives $3, 10, 12$ & $(u,v)$ blocks all-prime stack; $K(p) \not\subset \Gamma_0(p^2)$ blocks source-preserving fusion & S2, S5, S9 \\
\S\ref{sec:rationality}: Return stacks $\cR_T$ & Explicit $H^0, H^1$ of $[A_n/\Gamma]_{\conj}$; cubic $t^3-t-1$ control & Tate-split constant quotients $\Rightarrow$ trivial/Tate; no strict prime deletion & S2, S7, S9 \\
\S\ref{subsec:tate-ceiling}: Bounded flags \& $\sY_0(23)$ & Finite elliptic stacks; rank-$8$ $eW$ via $D$ or generic $C_2$ & Tate ceiling on flags; full Tate frames fail descent (Weil pairing); $eW$ is product control & S2, S7, S8 \\
\S\ref{subsec:excursions}--\ref{subsec:chebotarev-obstruction}: Excursions \& $Y_p$ & Coupled contraction; $1 + p^{a-b}$, $5/3$; local Drinfeld $F^2 = -p$ & Sums of Tate products (rank $2$, chosen transport); Chebotarev rules out global $F_p^2 = -p$ & S7, S8 \\
\S\ref{sec:bezout}: B\'ezout \& points on $\cG^{\Z}$ & Enough points (coherence); nonsplit $\rho$ and $\alpha_1 \smile \alpha_2$ on $U$ & Pointwise B\'ezout splits unshared data; index-$2$ slice \& stalk-invisible extensions & S1, S8 \\
\S\ref{subsec:nygaard}: Nygaard $\fC_p = [Z/T]$ & Non-rational geometric points; $3$ rational $4$-dim components & $\A^1$-retraction $\Rightarrow$ Tate cohomology; B\'ezout kills mixed $(2,3)$ chart & S1, S7, S8 \\
\S\ref{subsec:punctured}: Punctured $U_{\mathrm{punc}}$ & Free on $R$; distinct $\Fitt_2 = (a,b,c)$ and $[c/(ab)] \neq 0$ & $[c/(ab)] \mapsto 0$ on separation; $\End(\cA[1/(I_1 I_2)]) = \{\id\}$ & S4, S8, S9 \\
\S\ref{sec:witt-param}: Witt $A_0 = W_M(\Z_{(2,3)})$ & Connected with $2, 3$ nonunits; proper essential images in $\cC$ & No point model maps to $A_0$; char-$0$ ghosts abs.\ flat; shifts collapse, Tate cohom. & S1, S2, S6, S9 \\
\S\ref{sec:horizontal}: Structural $\PP^1_{W_M(R)}$ & Cartier char-$0$ graphs $\Gamma_\pm$ (generic motion); $\FEt(X)$ grid & $e_+^* \simeq e_-^*$ gives $\Delta\Pi$; tail lemma (all-horizontal); $\gamma$ blocks single neighbour & S2, S6, S8, S9 \\
\S\ref{subsec:rel-curve}: $\PP^1_A$ on $\cG^{\Z}$ & Independent regular torsors (passes screen); Cartier changes at marks & Componentwise curves split on $U$; creation class $h_2 - h_1$ not globally invariant & S7, S8, S9 \\
\S\ref{subsec:frame-slices}: Fermat \& framed $V_f$ & Smooth non-Tate Fermat through collision; $C_{23}\wr C_{23}$ on $V_f$ & $f=1$ gives $\Fin(\Pi^2)$; frame-dependent geometric monodromy does not descend to $B$ & S5, S8, S9 \\
\S\ref{subsec:derived-factorization}: Rigidity \& links & Exact $U \simeq E_1 \times E_2$; transverse Kummer link vs.\ $0$ at $C_=$ & Smooth-proper gives $\tr(\rho_0(g)\rho_0(h)^{-1})$; $Rj_*(A_1\boxtimes^{\mathbf L} A_2) \simeq K_1(A_1)\otimes^{\mathbf L} K_2(A_2)$ & S8, S9 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The refined two-leg dilemma}
\label{subsec:dilemma}

Collected in Table~\ref{tab:master-map} and Figure~\ref{fig:two-leg-dilemma}, Sections~\ref{sec:adelic}--\ref{sec:curves-links} replace any naive ``curve geometry vs.\ independent legs'' dichotomy with a sharper, strictly proved landscape across three tested regimes:

\begin{enumerate}
\item \emph{Structural legs through a single $\PP^1$-projection or subterminal target ($W_M(R_0)$, $\PP^1_{W_M(R)}$):} Connected integral Witt parameters hold both primes $2$ and $3$ simultaneously and $\PP^1_{W_M(R)}$ carries horizontal Cartier graphs that stay Cartier at characteristic-zero ghosts (with generic-only movement by Remark~\ref{rem:horiz-movement-caveat}). However, reading the two legs as structural maps $f\pi e_\pm \colon X \to S$ through a single $\PP^1$-projection (or through any subterminal target) forces $e_+^* \simeq e_-^*$ on $\FEt$, collapsing the arithmetic image to $\Delta\Pi$ ($|H|$ orbits instead of~$1$; Theorems~\ref{thm:horiz-diagonal} and~\ref{thm:common-target}, extending~\cite{Duc26-12535}). In addition, no point model of $\cG^{\Z}$ maps to $A_0$ (Proposition~\ref{prop:witt-connected}), vertical Cartier divisors vanish at characteristic-zero ghosts by absolute flatness (Theorem~\ref{thm:witt-flatness-cohom}), all-horizontal translates fail the bilateral tail axiom (Lemma~\ref{lem:horizontal-tail}), and single-neighbour equivariant extraction fails on $\Gamma_0(23)$ (Proposition~\ref{prop:horiz-closing}).

\item \emph{The independent-leg collision base $\cG^{\Z}$ with adelic, flag, Nygaard, and punctured constructions:} Under~\eqref{eq:standing-flc}~\cite{Duc26-twoleg}, $B = \cG^{\Z}$ \emph{already passes} the necessary regular-torsor transitivity screen on $U$ (Theorem~\ref{thm:common-target}(2)--(3)). Yet every adelic, flag, Nygaard, or punctured coupling built over it hits one of four walls:
  \begin{itemize}
  \item \emph{Tautological/flag Tate ceilings:} Tate-split constant-group quotients (Theorem~\ref{thm:rationality-triviality}), constant-lattice bounded Witt flags (Theorem~\ref{thm:tate-ceiling}), genus-zero shared Nygaard closings $\fC_p$ retracting to $\G_m^4 \times BT$ (Theorem~\ref{thm:nygaard-tate}, with B\'ezout killing any mixed $(2,3)$ chart), and chosen-transport residue/generic excursions ($1 + p^{a-b}$ and $5/3$, Proposition~\ref{prop:excursions}) yield sums of products of one-leg Tate characters with translate rank at most~$2$;
  \item \emph{Vanishing on separation:} nonconstant collision invariants such as $[c/(ab)]$ (Theorem~\ref{thm:punctured-lattices}) die on $(a, b) = (1)$;
  \item \emph{Failure of all-prime / infinite-level descent:} the $(u,v)$ neighbourhood obstruction on $S_{\et}$ (Theorem~\ref{thm:no-all-prime-stack}), $K(p) \not\subset \Gamma_0(p^2)$ fusion failure (Proposition~\ref{prop:no-fusion-iso}), and the Weil-pairing cyclotomic-kernel obstruction (Remark~\ref{rem:elliptic-and-D}) block globalizing pointwise or finite-level stacks across all primes;
  \item \emph{Global continuity failure or imported control:} local non-Tate Drinfeld curves ($F_p^2 = -p$) fail the Chebotarev splitting-prime test (Theorem~\ref{thm:chebotarev-obstruction}), while importing elliptic moduli yields only a product-controlled projector (Remark~\ref{rem:elliptic-and-D}).
  \end{itemize}

\item \emph{Relative curves, framed slices, and punctured-neighbourhood links directly over $\cG^{\Z}$ (Section~\ref{sec:curves-links}):} Placing $\PP^1_A$ directly over $\cG^{\Z}$ and reading the legs via zero-section intersections $Z_i = \Spec D_i$ keeps the regular torsors transitive on $B$, $U$, and the frame/flag slices while realizing horizontal Cartier modifications and keeping tails in the coefficient base (Proposition~\ref{prop:rel-curve-p1})---refuting any claim that curve geometry forces leg coincidence. Likewise, the smooth genus-$231$ Fermat deformation shows that non-Tate cohomology survives through collision (Proposition~\ref{prop:fermat-non-tate}). Nevertheless, every canonical construction computed on $\cG^{\Z}$ still turns out to be \emph{one-slot}:
  \begin{itemize}
  \item componentwise relative curves split on separated models $N_1 \times N_2$, and the creation class $h_2 - h_1$ fails global invariance (Proposition~\ref{prop:rel-curve-p1}(3) and Theorem~\ref{thm:componentwise-curve});
  \item finite covers of principal framed opens $V_f$ acquire non-abelian $C_{23}\wr C_{23}$ monodromy that acts independently in each slot and does not descend to $B/L_{\mathrm{fr}}$ or $B$, while $f = 1$ returns $\Fin(\Pi^2)$ (Theorem~\ref{thm:frame-slice-flc});
  \item smooth-proper one-factor axis evaluations yield only $S(g, h) = \tr(\rho_0(g)\rho_0(h)^{-1})$ from the imported origin cohomology (Proposition~\ref{prop:smooth-proper-rigidity});
  \item because the separated open is itself a product of topoi $V^\circ \simeq E_1 \times E_2$, the canonical punctured-neighbourhood direct image factors in the derived category as $Rj_*(A_1 \boxtimes^{\mathbf L} A_2) \simeq K_1(A_1) \otimes^{\mathbf L} K_2(A_2)$, with the transverse Kummer link~\eqref{eq:transverse-link} and the zero equal-mark link both failing to cross-couple the two arithmetic slots (Theorem~\ref{thm:derived-factorization}).
  \end{itemize}
\end{enumerate}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,216)(0,0)
  \put(0,0){\includegraphics{figures/fig3_two_leg_dilemma.pdf}}
  \put(210,200){\makebox(0,0){\scriptsize\bfseries Wall~B Goal: Rank-Two, Two-Leg Shtukas over $\Spec\Z[1/23]$}}
  \put(210,188){\makebox(0,0){\tiny Requirements S1--S9 \;+\; moving prime-aware positions over adelic $\mathrm{Bun}_G$ (S2+S3)}}
  \put(69,150){\makebox(0,0){\scriptsize\bfseries 1. Structural $\PP^1$ / Target}}
  \put(69,131){\makebox(0,0){\tiny $W_M(R_0)$, $\PP^1_{W_M(R)}$ (\S\S\ref{sec:witt-param}--\ref{sec:horizontal})}}
  \put(69,117){\makebox(0,0){\tiny $\bullet$ $e_+^*\simeq e_-^*$ on $\FEt \implies \Delta\Pi$}}
  \put(69,105){\makebox(0,0){\tiny $\bullet$ Fails transitivity ($|H|$ orbits)}}
  \put(69,93){\makebox(0,0){\tiny $\bullet$ Flat char-$0$ ghosts; tail lemma}}
  \put(69,76){\makebox(0,0){\tiny\itshape Legs collapse to diagonal}}
  \put(210,150){\makebox(0,0){\scriptsize\bfseries 2. $\cG^{\Z}$ Adelic / Flag}}
  \put(210,131){\makebox(0,0){\tiny $\sS_{p,q},\cU_\Sigma,\fC_p,U_{\mathrm{punc}}$ (\S\S\ref{sec:adelic}--\ref{sec:nygaard-punctured})}}
  \put(210,117){\makebox(0,0){\tiny $\bullet$ Passes transitivity on $U$}}
  \put(210,105){\makebox(0,0){\tiny $\bullet$ $(u,v)$, $K(p)$ fusion, Chebotarev}}
  \put(210,93){\makebox(0,0){\tiny $\bullet$ Taut.\ flags $\Rightarrow 5/3$; $[c/(ab)]\mapsto 0$}}
  \put(210,76){\makebox(0,0){\tiny\itshape Independent legs; Tate/vanishing}}
  \put(351,150){\makebox(0,0){\scriptsize\bfseries 3. $\cG^{\Z}$ Curves \& Links}}
  \put(351,131){\makebox(0,0){\tiny $\PP^1_A$, Fermat, $V_f$, $Rj_*$ (\S\ref{sec:curves-links})}}
  \put(351,117){\makebox(0,0){\tiny $\bullet$ Curve passes screen; non-Tate}}
  \put(351,105){\makebox(0,0){\tiny $\bullet$ Comp.\ curves split; $V_f\not\to B$}}
  \put(351,93){\makebox(0,0){\tiny $\bullet$ $U\simeq E_1\times E_2$: $Rj_*$ factors}}
  \put(351,76){\makebox(0,0){\tiny\itshape Canonical outputs stay one-slot}}
  \put(210,41){\makebox(0,0){\scriptsize\bfseries The Remaining Datum (cf.\ Geometric K\"unneth Problem of \texttt{2612.12535v1})}}
  \put(210,27){\makebox(0,0){\tiny On $\cG^{\Z}$ (already passing the necessary transitivity screen on $U$), every canonical construction computed so far is one-slot.}}
  \put(210,15){\makebox(0,0){\tiny What remains is an \emph{intrinsic non-one-slot gluing at collision} surviving separation/deletion without identifying the torsors.}}
\end{picture}
\caption{The refined two-leg dilemma across the three tested regimes (Sections~\ref{sec:adelic}--\ref{sec:curves-links}) and the exact remaining datum. Structural legs through one $\PP^1$-projection fail the necessary regular-torsor transitivity screen; $\cG^{\Z}$ and its relative curve $\PP^1_A$ pass that screen, yet every canonical construction computed on $\cG^{\Z}$ factors into one-slot operations, isolating an intrinsic non-one-slot gluing at collision.}
\label{fig:two-leg-dilemma}
\end{figure}

\subsection{The remaining gluing datum and the residual K\"unneth problem}
\label{subsec:open-slot}

The results of Sections~\ref{sec:adelic}--\ref{sec:curves-links} do not establish impossibility of Wall~B in full generality, nor do they leave regular-torsor transitivity as an unmet requirement. Rather, they sharpen the problem into two precise statements:

\begin{enumerate}
\item \emph{Necessary negative screen (already met on $\cG^{\Z}$ and its relative curve):} Regular-torsor transitivity on separated components (Theorem~\ref{thm:common-target}(3), cf.~\cite{Duc26-12535}) is a \emph{necessary negative screen}, not a decisive sufficient condition: it immediately eliminates structural legs through a single $\PP^1$-projection or subterminal target (Theorem~\ref{thm:horiz-diagonal}), while $\cG^{\Z}$ under~\eqref{eq:standing-flc} and its zero-section relative curve $\PP^1_A$ of Proposition~\ref{prop:rel-curve-p1} already pass it (and keep bilateral tails separated from horizontal Cartier equations).
\item \emph{The remaining datum on $\cG^{\Z}$---an intrinsic non-one-slot gluing at collision:} Because the separated open of $\cG^{\Z}$ (and of every principal framed open $V_f$) is a product of topoi $E_1 \times E_2$, every canonical construction computed so far---componentwise relative curves (Theorem~\ref{thm:componentwise-curve}), bounded flag towers (Theorem~\ref{thm:tate-ceiling}), finite covers descending to $B/L_{\mathrm{fr}}$ (Theorem~\ref{thm:frame-slice-flc}), smooth-proper one-factor axis evaluations (Proposition~\ref{prop:smooth-proper-rigidity}), and the canonical punctured-neighbourhood direct image $Rj_*(A_1 \boxtimes^{\mathbf L} A_2) \simeq K_1(A_1) \otimes^{\mathbf L} K_2(A_2)$ (Theorem~\ref{thm:derived-factorization})---is \emph{one-slot}. What remains open is therefore an \emph{intrinsically produced gluing morphism at collision} that:
  \begin{itemize}
  \item does not factor through the two one-slot comparisons $K_1, K_2$ or componentwise base-change diagrams (escaping Theorems~\ref{thm:componentwise-curve} and~\ref{thm:derived-factorization}), even after frame descent and removal of prescribed arithmetic contractions;
  \item survives separation and prime deletion without identifying the two pulled-back regular torsors (unlike $[c/(ab)] \mapsto 0$ in Theorem~\ref{thm:punctured-lattices} and the diagonal collapse in Theorem~\ref{thm:horiz-diagonal}); and
  \item produces a rank-two arithmetic realization whose independent translates span all four matrix directions and pass the Chebotarev splitting-prime screen (Counterexample~\ref{cex:cubic} and Theorem~\ref{thm:chebotarev-obstruction}) without importing a modular curve, Jacobian, or chosen radical/Galois cover as external input.
  \end{itemize}
\end{enumerate}

This conclusion connects directly to the residual \emph{geometric K\"unneth problem} identified in the preceding paper~\cite[\S\S 10--11]{Duc26-12535}. There, at the level of finite covers and cyclotomic descent, the remaining gap between pure product controls ($B\Pi \times B\Pi$ or formal cyclotomic products) and a genuine two-leg base over $\Spec\Z[1/23]$ was to construct an irreducible non-product geometric correspondence coupling the two arithmetic factors without collapsing them to $\Delta\Pi$ or passing through a cyclotomic relation. Here, moving from finite covers to rank-two modification moduli, relative curves, framed opens, and derived links over $\cG^{\Z}$ lands on the exact same structural boundary in derived form: independent regular torsors are already achieved on $U \simeq E_1 \times E_2$, and all tested canonical pushforwards factor along that product, leaving an intrinsic non-one-slot gluing at collision as the sole unconstructed datum.


\end{document}